\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!50!black]{hyperref}

\hypersetup{
  pdftitle={Swan Conductors of a Frobenius-Lifting Belyi Family},
  pdfauthor={Ziyan Song},
  pdfkeywords={Belyi maps, Swan conductors, Frobenius lifts, Fermat quotients, arithmetic surfaces, abc conjecture}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Main Theorem}

\newtheorem{introthm}{Theorem}

\newtheorem{introcor}[introthm]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\tphi}{\widetilde{\varphi}}
\newcommand{\tA}{\widetilde{A}}
\newcommand{\tD}{\widetilde{\mathcal{D}}}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\Art}{\operatorname{Art}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\orb}{\Delta^{\mathrm{orb}}}
\newcommand{\tdeg}{\widetilde{\deg}}
\newcommand{\Sbad}{S_{\mathrm{bad}}}
\newcommand{\Sexc}{S_{\mathrm{exc}}}
\newcommand{\Iv}{[\,2\mid m\,]}

\begin{document}

\title{Swan Conductors of a Frobenius-Lifting Belyi Family}

\author{Ziyan Song}
\date{December 2026}


\begin{abstract}
Tan's cubic orders $\Z[W]/(W^3+3abW+2ab^2)$, attached to coprime triples $a+b=c$, are the fibres over $[a:b]$ of the Belyi map $\varphi_3(w)=-w^3/(3w+2)$. We study the odd-degree generalisation $\varphi_p(w)=-w^p/(pw+p-1)$ at the prime $p$ equal to its degree. There $\varphi_p$ reduces to the Frobenius, and we show that the $p$-adic arithmetic of its fibres is read off from a single arithmetic surface. The minimal log-resolution of $\varphi_p$ over $\Zp$ has special fibre consisting of a Frobenius component $F_0$, a $(-1)$-curve $F_\infty$ and a chain $E_1,\dots,E_{p-2}$. Our Main Theorem matches this configuration with a complete classification of the $p$-adic fibre algebras and of the Swan conductors of the Jacobians of $y^2=W^p+pab^{p-2}W+(p-1)ab^{p-1}$. The section $[a:b]$ receives a geometric budget $I_p\le p$; at the marks $p\mid abc$ the budget is spent according to the conservation law $2\gamma_p+\Sw_p+\orb_p=p$ with $\gamma_p\ge0$. On $F_0$ the reduced special fibre sees nothing, and the wild/tame alternative is decided at first order by the Fermat-quotient congruence $\delta\lambda\equiv\lambda(\lambda+1)\pmod p$. As a consequence, the $p$-part of the residual in the $abc$ height identity of $\varphi_p$ lies in $[0,\log p]$, with both extremes characterised geometrically. The general input is an arithmetic logarithmic Riemann--Hurwitz formula on regular models together with a conservation law at a rational mark, valid for finite flat orders of any degree. All computational claims are verified by an accompanying SageMath script.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

%======================================================================
\section{Introduction}\label{sec:intro}
%======================================================================

\subsection{Background}\label{ss:background}

\emph{The $abc$ conjecture and Belyi maps.}
For a triple of coprime integers with $a+b=c$, the $abc$ conjecture of Masser and Oesterl\'e \cite{Oesterle} predicts that $c$ is rarely much larger than the radical $\rad(abc)$: for every $\varepsilon>0$ one should have $|c|\ll_\varepsilon \rad(abc)^{1+\varepsilon}$. A triple $a+b=c$ is the same thing as a rational point $P=[a:b]$ of $\PP^1\smallsetminus\{0,-1,\infty\}$, and $\rad(abc)$ records the primes at which $P$ meets the three marked points. Belyi's theorem \cite{Belyi} says that every curve over $\overline{\Q}$ admits a map to $\PP^1$ branched only over $\{0,1,\infty\}$; Elkies \cite{Elkies} combined this with $abc$ to deduce Mordell's conjecture, and Vojta \cite{Vojta-abc} reformulated the mechanism as an inequality between heights and truncated counting functions. The common thread is a \emph{height identity}: pulling back the log-canonical height along a Belyi map $\varphi$, the discrepancy is a sum of local terms at the bad primes of $\varphi$. Understanding these local terms is the subject of this paper.

\emph{Tan's cubic orders and Roulleau's equivalence.}
Studying triple covers of surfaces, Tan \cite{Tan} attached to $a+b=c$ the cubic $W^3+3sW+2t$ with $(s,t)=(ab,ab^2)$, i.e.\ the order
\[
A_{a,b}=\Z[W]/(W^3+3abW+2ab^2),\qquad \Disc A_{a,b}=-108\,a^2b^3c .
\]
Its fibre algebra is the $2$-torsion algebra of $E_{a,b}\colon y^2=W^3+3abW+2ab^2$. Roulleau \cite{Roulleau} recently showed that the $abc$ conjecture over $\Q$ is equivalent to its restriction to triples for which $\Q[W]/(W^3+3abW+2ab^2)\cong\Q(\sqrt[3]{2})$, the height being recovered from the index of $A_{a,b}$ in $\cO_{\Q(\sqrt[3]{2})}$. That is a global statement. Our viewpoint is local: with $\lambda=a/b$ and $W=bw$,
\[
W^3+3abW+2ab^2=b^3\bigl(w^3+3\lambda w+2\lambda\bigr),\qquad
w^3+3\lambda w+2\lambda=0\iff \lambda=\varphi_3(w):=-\frac{w^3}{3w+2},
\]
and $\varphi_3$ is a Belyi map branched exactly over $\lambda\in\{0,\infty,-1\}$, i.e.\ over $a=0$, $b=0$, $c=0$. Thus Tan's order is the fibre of $\varphi_3$ over $P=[a:b]$, and its discriminant, index and conductor at a prime are governed by how the section $\sigma_P$ meets a model of $\varphi_3$.

\emph{Wild ramification and Swan conductors.}
Over a $p$-adic field $K$, the conductor of a Galois representation $\rho$ splits as $\Art(\rho)=(\dim\rho-\dim\rho^{I_K})+\Sw(\rho)$, where the tame part counts non-invariant directions and the Swan conductor $\Sw(\rho)\ge0$ measures wild ramification \cite{Serre-LF}. For an \'etale algebra $E=\prod_w L_w$ and its permutation representation $\rho_E$, $\Art(\rho_E)$ is the discriminant exponent, and $\Sw(\rho_E)=0$ exactly when $E$ is tamely ramified. Beckmann \cite{Beckmann} and Conrad \cite{Conrad} showed that when one specialises a Galois cover at a prime $\ell$ not dividing the order of the monodromy group, the inertia of the fibre is cyclic and determined by the contact order of the point with the branch locus (Abhyankar's lemma). At primes $p$ dividing the monodromy order, much less is known: the conductor depends on finer information than the contact order. The family studied here is a test case in which this finer information can be computed completely.

\emph{Fermat quotients and $p$-derivations.}
For $x\in\Z_p^\times$ the Fermat quotient is $q_p(x)=(x^{p-1}-1)/p$, and Buium's $p$-derivation \cite{Buium} is $\delta x=(x-x^p)/p=-x\,q_p(x)$. The classical criterion of Wieferich, and Silverman's observation that $abc$ implies infinitely many non-Wieferich primes \cite{Silverman-Wieferich}, show that $q_p$ is tied to the $abc$ circle of ideas. Here $q_p$ appears geometrically: it is the coordinate that a Frobenius lift sees on the first-order thickening $\Z/p^2$.

\subsection{The family}\label{ss:family}
The fibre picture extends to every odd degree $n=2g+1\ge3$:
\begin{equation}\label{eq:family}
\varphi_n(w)=-\frac{w^n}{nw+n-1},\qquad
F^{(n)}_{a,b}(W)=W^n+nab^{n-2}W+(n-1)ab^{n-1},\qquad
C^{(n)}_{a,b}\colon y^2=F^{(n)}_{a,b}(W),
\end{equation}
with $F^{(n)}_{a,b}(bw)=b^n\bigl(w^n+n\lambda w+(n-1)\lambda\bigr)$, so the roots of $F^{(n)}_{a,b}$ are the fibre of $\varphi_n$ over $\lambda$. The curve $C^{(n)}_{a,b}$ is hyperelliptic of genus $g$, and (Proposition~\ref{prop:belyi})
\begin{equation}\label{eq:disc}
\Disc_W F^{(n)}_{a,b}=(-1)^{\binom n2}\,n^n(n-1)^{n-1}\,a^{n-1}b^{n(n-2)}c .
\end{equation}
The bad primes are those dividing $n(n-1)abc$. At $\ell\nmid n(n-1)$ all ramification is tame and the Beckmann--Conrad theory applies. The prime $p=n$ behaves differently:
\[
\varphi_p(w)\equiv w^p\pmod p ,
\]
so $\varphi_p$ is a \emph{lift of Frobenius} over $\Zp$. We give a complete description of the fibres of $\varphi_p$ at this prime, and show that it is encoded by the geometry of one arithmetic surface.

\subsection{The Main Theorem}\label{ss:main}
Fix an odd prime $p$. Let $\tphi_p\colon\cY\to\PP^1_{\Zp}$ be the minimal log-resolution of $\varphi_p$ (Definition~\ref{def:minlog}) and let $V=V_{\varphi_p}$ be its \emph{vertical log-canonical defect}: the vertical divisor by which the characteristic-zero isomorphism $\varphi_p^*\omega_{\PP^1}(0+\infty+[-1])\cong\omega_{\PP^1}(\varphi_p^{-1}\{0,\infty,-1\}_{\mathrm{red}})$ fails to extend over $\Zp$ (Theorem~\ref{thm:A}). For a coprime triple $a+b=c$ with $abc\ne0$ put $P=[a:b]$, $\cH=\sigma_P(\Spec\Zp)$, and write $\tphi_p^*\cH=\cF_P+\cE_P$ with $\cF_P$ horizontal (the closure of $\varphi_p^{-1}(P)$) and $\cE_P$ vertical. The \emph{geometric budget} of $P$ is
\[
I_p(a,b,c):=(\cF_P\cdot V)_p .
\]
On the arithmetic side let $E_p=\Qp[W]/(F^{(p)}_{a,b})$, let $\rho_{E_p}$ be its permutation representation, $d_p=v_p(\Disc E_p)$, and $J=\Jac C^{(p)}_{a,b}$. Write $r=v_p(a)$, $s=v_p(b)$, $m=v_p(c)$ (at most one is positive), $a=p^ra_0$ with $p\nmid a_0$, and $\lambda=a/b$ when $p\nmid b$.

\begin{maintheorem}\label{thm:main}
Let $p$ be an odd prime and $(a,b,c)$ coprime integers with $a+b=c$, $abc\ne0$.
\begin{enumerate}[label=\textup{(\Roman*)}]
\item \textup{(Geometry.)} The special fibre of $\cY$ is $F_0+F_\infty+\sum_{k=1}^{p-2}kE_k$ with the dual graph of Figure~\ref{fig:dualgraph}; $\tphi_p|_{F_0}$ is the Frobenius of $\PP^1_{\Fp}$, and
\[
V|_p=F_0+\sum_{k=1}^{p-2}(k-1)E_k,\qquad(\tphi_p^*\cH\cdot V)_p=p .
\]
Every component $\Gamma\ne F_0$ attains the lower bound $\ord_\Gamma V=m_\Gamma-1$ of Theorem~\ref{thm:A}\textup{(ii)}. The section $\sigma_P$ meets the special fibre as in Table~\ref{tab:dictionary}, and
\[
I_p=\begin{cases}p,&p\nmid bc,\\ p-\min(s,p),&p\mid b,\\ p-\min(m,3),&p\mid c.\end{cases}
\]
\item \textup{(Arithmetic.)} $\Sw_p(J)=\Sw_p(\rho_{E_p})$. If $p\mid abc$, then at the mark met by $\sigma_P$
\[
2\gamma_p+\Sw_p(J)+\orb_p=p,\qquad \gamma_p\ge0,
\]
with $\gamma_p,\orb_p$ as in Table~\ref{tab:classification}. More precisely:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $p\mid bc$, then $\Sw_p(J)$ depends only on the position of $\sigma_P$ on $\cY$; on $F_\infty$ arithmetic equals geometry: $\Sw_p(J)=I_p=p-s$ for $1\le s\le p-1$;
\item if $p\nmid bc$, then $\sigma_P$ passes through $F_0$ and $I_p=p$ regardless of $P$. If $p\mid a$ and $p\nmid r$, then $\Sw_p(J)=p$. Otherwise $\Sw_p(J)\in\{0,1\}$ and
\[
\Sw_p(J)=0\iff\begin{cases}\delta\lambda\equiv\lambda(\lambda+1)\pmod p,&p\nmid a,\\ q_p(a_0/b)\equiv-1\pmod p,&r=pq,\ q\ge1.\end{cases}
\]
\end{enumerate}
\item \textup{(Residual.)} The fibre-averaged $p$-adic residual $R_p^{(p)}=\frac1p\,(I_p-p\eta_p)\log p$ of the height identity in Corollary~\ref{cor:C} is given by the last column of Table~\ref{tab:dictionary}; here $p\eta_p=\Sw_p(\rho_{E_p})$ if $p\mid abc$ and $p\eta_p=d_p$ otherwise. Hence $0\le R_p^{(p)}\le\log p$, and for $p\ge5$
\[
R_p^{(p)}=\log p\iff\text{case }p\text{A-0b},\qquad R_p^{(p)}=0\iff\text{case }p\text{O-1},\ p\text{A-t or }p\text{B}.
\]
\end{enumerate}
\end{maintheorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  node/.style={circle,draw,fill=black,inner sep=1.6pt},
  frob/.style={circle,draw,fill=white,very thick,inner sep=2.4pt},
  hor/.style={-{Stealth[length=2mm]},dashed}]
  \node[node,label=below:{$E_1$},label=above:{\scriptsize$(1,0)$}] (E1) at (0,0) {};
  \node[node,label=below:{$E_2$},label=above:{\scriptsize$(2,1)$}] (E2) at (1.6,0) {};
  \node at (2.6,0) {$\cdots$};
  \node[node,label=below:{$E_{p-2}$},label=above:{\scriptsize$(p-2,p-3)$}] (Ep) at (3.6,0) {};
  \node[frob,label=below:{$F_0$},label=above:{\scriptsize$(1,1)$}] (F0) at (6,0) {};
  \node[node,label=below:{$F_\infty$},label=above:{\scriptsize$(1,0)$}] (Fi) at (8.2,0) {};
  \draw (E1)--(E2); \draw (E2)--(2.2,0); \draw (3.0,0)--(Ep); \draw (Ep)--(F0); \draw (F0)--(Fi);
  \draw[hor] (-1.1,0.9) -- (E1) node[pos=0,left] {$\widetilde{[-1]}$};
  \draw[hor] (4.7,-1.3) -- (Ep) node[pos=0,below] {$Z_{p-2}$};
  \draw[hor] (7.0,-1.3) -- (F0) node[pos=0,below] {$\widetilde{[0]}$};
  \draw[hor] (9.3,0.9) -- (Fi) node[pos=0,right] {$\widetilde{[\infty]}$};
  \draw[decorate,decoration={brace,amplitude=5pt}] (-0.2,1.05) -- (3.8,1.05)
     node[midway,above=6pt,align=center,font=\scriptsize] {$p\mid c$: cases C\\ budget $p-\min(m,3)$};
  \draw[decorate,decoration={brace,amplitude=5pt}] (5.4,1.05) -- (6.6,1.05)
     node[midway,above=6pt,align=center,font=\scriptsize] {$p\nmid bc$: O, A\\ Fermat quotient};
  \draw[decorate,decoration={brace,amplitude=5pt}] (7.7,1.05) -- (8.7,1.05)
     node[midway,above=6pt,align=center,font=\scriptsize] {$p\mid b$: B\\ $\Sw_p=I_p$};
\end{tikzpicture}
\caption{Special fibre of the minimal log-resolution $\cY\to\PP^1_{\Zp}$ of $\varphi_p$ ($p\ge5$). Nodes are vertical components labelled $(m_\Gamma,\ord_\Gamma V)$; dashed arrows are the horizontal boundary curves. Only the Frobenius component $F_0$ (open node) has $\ord_\Gamma V>m_\Gamma-1$. Braces show where $\sigma_P$ meets the fibre and the resulting regime.}
\label{fig:dualgraph}
\end{figure}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lllcccc@{}}
\toprule
Case & Condition & $\sigma_P$ on $\cY_{\Fp}$ & $\cE_P$ & $I_p$ & $\Sw_p(J)$ & $R^{(p)}_p/\log p$\\
\midrule
$p$O-1 & $p\nmid abc$, $\delta\lambda\not\equiv\lambda(\lambda+1)$ & $F_0$, generic & $0$ & $p$ & $1$ & $0$\\
$p$O-2 & $p\nmid abc$, $\delta\lambda\equiv\lambda(\lambda+1)$ & $F_0$, generic & $0$ & $p$ & $0$ & $2/p$\\
$p$A-0a & $r\in p\Z_{>0}$, $q_p(a_0/b)\not\equiv-1$ & $F_0\cap\widetilde{[0]}$ & $0$ & $p$ & $1$ & $(p-1)/p$\\
$p$A-0b & $r\in p\Z_{>0}$, $q_p(a_0/b)\equiv-1$ & $F_0\cap\widetilde{[0]}$ & $0$ & $p$ & $0$ & $1$\\
$p$A-t & $r\not\equiv0\pmod p$ & $F_0\cap\widetilde{[0]}$ & $0$ & $p$ & $p$ & $0$\\
$p$B-$s$ & $1\le s\le p-1$ & $F_\infty$ & $sF_\infty$ & $p-s$ & $p-s$ & $0$\\
$p$B-$p$, $p$B-$\infty$ & $s\ge p$ & $F_\infty$ & $pF_\infty$ & $0$ & $0$ & $0$\\
$p$C-1 & $m=1$ & chain & $\sum_k kE_k$ & $p-1$ & $2$ & $(p-3)/p$\\
$p$C-$\infty$ & $m\ge2$ & chain & $\sum_k c_kE_k$ & $p-\min(m,3)$ & $0$ & $1-\min(m,3)/p$\\
\bottomrule
\end{tabular}}
\caption{The geometry--arithmetic dictionary for $\varphi_p$, $p\ge5$. Here $c_k=\min(k+2,mk)$ and congruences are modulo $p$. For $p=3$ the table holds verbatim except in case 3C-2 ($m=2$), where $\Sw_3(J)=1$ and $R^{(3)}_3=0$ (\S\ref{ss:tan}). Full local data are in Table~\ref{tab:classification}.}
\label{tab:dictionary}
\end{table}

\emph{How to read the theorem.} There are three regimes, one for each part of Figure~\ref{fig:dualgraph}.
\begin{itemize}[leftmargin=*]
\item \emph{On $F_\infty$, geometry is arithmetic.} If $1\le s\le p-1$, the section climbs $F_\infty$ with multiplicity $s$, its budget drops to $p-s$, and the Swan conductor uses all of it. The residual vanishes.
\item \emph{On the chain, the budget is spent tamely.} If $p\mid c$, the vertical part $\cE_P$ covers the whole chain, but its pairing with $V$ saturates at depth $3$. For $m\ge2$ the fibre is tame and the budget is absorbed by $\gamma_p$ and $\orb_p$ (the one exception is Tan's case 3C-2).
\item \emph{On $F_0$, arithmetic sees what geometry cannot.} If $p\nmid bc$ the section lands on the Frobenius component, where $\tphi_p$ is inseparable and the reduced fibre records only $I_p=p$. The decision is made on $\cY\otimes\Z/p^2$: since $\varphi_p$ lifts Frobenius, its image modulo $p^2$ is the solution set of the arithmetic differential equation $\delta\lambda=\lambda(\lambda+1)$, whose right-hand side vanishes exactly at the other two branch points $0$ and $-1$ (Proposition~\ref{prop:pO}).
\end{itemize}

\subsection{The general mechanism}\label{ss:mechanism}
The Main Theorem instantiates two general statements about a finite separable cover $\varphi\colon Y\to X$ of curves over a number field $K$, proved in Section~\ref{sec:defect}. Mark a reduced divisor $D_X\supseteq\mathrm{Branch}(\varphi)$ and put $D_Y=(\varphi^{-1}D_X)_{\mathrm{red}}$. In characteristic zero the differential of $\varphi$ gives a log-crepant isomorphism
\begin{equation}\label{eq:logcrepant}
\iota_\varphi\colon\varphi^*\omega_{X/K}(D_X)\xrightarrow{\ \sim\ }\omega_{Y/K}(D_Y).
\end{equation}
Over $\cO_K$ this isomorphism leaves behind a vertical divisor. Let $\cD_X,\cD_Y$ be the closures of $D_X,D_Y$ in regular models $\cX,\cY$, and $\tD_Y=(\tphi^{-1}\cD_X)_{\mathrm{red}}$.

\begin{introthm}[Arithmetic log Riemann--Hurwitz; Theorem~\ref{thm:A-full}]\label{thm:A}
Let $\tphi\colon\cY\to\cX$ be a model of $\varphi$ over $\cO_K$ with $\cX,\cY$ regular.
\begin{enumerate}
\item There is a unique vertical Cartier divisor $V_\varphi$, supported over a finite set $\Sbad(\tphi)$, with $\omega_{\cY/\cO_K}(\cD_Y)\cong\tphi^*\omega_{\cX/\cO_K}(\cD_X)\otimes\cO_\cY(V_\varphi)$.
\item At a smooth log-pair prime every vertical component $\Gamma$ satisfies $\ord_\Gamma V_\varphi\ge m_\Gamma-1\ge0$, with an explicit criterion for equality.
\item For $P\in(X\smallsetminus D_X)(K)$, $Q\in\varphi^{-1}(P)$ and $F=K(Q)$,
\[
h_\cY(Q)-N_F^{(1)}(\tD_Y,Q)-d_F=h_\cX(P)-N_K^{(1)}(\cD_X,P)-d_K+\tdeg_F\bigl(\sigma_Q^*V_\varphi-W_{\varphi,F}\bigr),
\]
where $W_{\varphi,F}$ is the logarithmic different of $(\cO_F,B_Q)/(\cO_K,B_P)$; its local degree is the Swan conductor of the fibre at primes of $B_P$ and the Artin conductor elsewhere.
\end{enumerate}
\end{introthm}

The second statement localises at a rational mark $D$ on a smooth local model of the base. Suppose $\sigma_P$ meets $D$ to order $v\ge1$ at $\mathfrak p$, let $\{e_j\}$ be the geometric ramification indices above $D$, and let $\beta_\mathfrak p$ be the valuation of the unit part of the trace discriminant of a finite flat order model $\cA$ along the section (\S\ref{ss:conservation}).

\begin{introthm}[Conservation at a mark; Theorem~\ref{thm:B-full}]\label{thm:B}
For every finite flat order model $\cA$ of $\varphi$, of any degree, over $\widehat\cO_{K,\mathfrak p}[[t]]$ at a rational mark $D$,
\[
2\gamma_{\mathfrak p,D}+\Sw_\mathfrak p(\rho_{E_P})+\orb_\mathfrak p(D,v)=\beta_\mathfrak p ,
\]
where $\orb_\mathfrak p=\sum_j\gcd(e_j,v)-\dim\rho_{E_P}^{I_\mathfrak p}$ is an orbit defect and the index defect $\gamma_{\mathfrak p,D}$ is unconditionally nonnegative. If $\cA$ comes from a global order model, then outside a finite set of primes independent of $P$ one has $\gamma_{\mathfrak p,D}=\Sw_\mathfrak p(\rho_{E_P})=\orb_\mathfrak p(D,v)=0$.
\end{introthm}

The orbit defect compares the number of inertia orbits predicted by Abhyankar's lemma with the actual one; at tame primes it vanishes, recovering Beckmann--Conrad. The quantities $\beta_\mathfrak p$ and $\gamma_{\mathfrak p,D}$ depend on the order model, but the identity holds for every choice; the resulting bound $\Sw_\mathfrak p+\orb_\mathfrak p\le\beta_\mathfrak p$ is most useful when $\beta_\mathfrak p$ is small and explicit. For $\varphi_p$, the discriminant \eqref{eq:disc} gives $\beta_p=p$ at every mark. The nonnegativity of $\gamma$ comes from a normalisation bound for orders over the two-dimensional regular local ring $\cO_K[[t]]$ (Theorem~\ref{thm:twostep}), proved by a valuative filtration that needs no regularity assumption on the normalisation.

\subsection{Consequences}\label{ss:consequences}
Specialising Theorem~\ref{thm:A}(iii) to $\varphi_p$ places the family in the height framework of Elkies \cite{Elkies} and Vojta \cite{Vojta-abc}. This does \emph{not} advance the $abc$ conjecture: the left-hand side below is not bounded unconditionally. What it does is make the local bookkeeping at the wild prime $p$ completely explicit.

\begin{introcor}[$abc$ height identity with exact $p$-adic residual]\label{cor:C}
Let $p$ be an odd prime and $a+b=c$ a coprime triple of positive integers. Fix a regular model $\tphi_p\colon\cY\to\PP^1_\Z$ extending the minimal log-resolution over $\Zp$ and contracted as in Lemma~\ref{lem:contract} over each prime $\ell\mid p-1$. Metrise $\omega_{\PP^1_\Z}(\{0,\infty,-1\})\cong\cO(1)$ by the sup-norm in the basis $\eta_0=\frac{d\lambda}{\lambda(\lambda+1)}$, $\eta_1=\frac{d\lambda}{\lambda}$, and pull the metric back to $\omega_{\cY/\Z}(\cD_Y)$ via $\iota_{\varphi_p}$. For $Q\in\varphi_p^{-1}([a:b])$ and $F=\Q(Q)$,
\[
h_\cY(Q)-N_F^{(1)}(\tD_Y,Q)-d_F=\log c-\log\rad(abc)+R_p(Q),\qquad R_p(Q)=\tdeg_F\bigl(\sigma_Q^*V_{\varphi_p}-W_{\varphi_p,F}\bigr),
\]
and:
\begin{enumerate}
\item $R_p(Q)$ is supported on the primes $\ell\mid p(p-1)$. If $F^{(p)}_{a,b}$ is irreducible (or after averaging over the fibre, weighting $Q$ by $[\Q(Q):\Q]$), its $\ell=p$ component is the quantity $R_p^{(p)}\in[0,\log p]$ of the Main Theorem.
\item Under the same proviso, $-C_p^-\le R_p\le C_p^+$, where $C_p^+=\log p+\frac{p-1}{p}\log(p-1)$ and $C_p^-=\sum_{\ell\mid p-1}(1+\lfloor\log_\ell p\rfloor)\log\ell$.
\item For Tan's family ($p=3$), $0\le R^{(3)}_3\le\log 3$; it vanishes outside 3O-2 and 3A-0, and equals $\log 3$ exactly on 3A-0b, e.g.\ at $(1107,1,1108)=(3^3\cdot41,\,1,\,2^2\cdot277)$.
\end{enumerate}
\end{introcor}

\begin{introcor}[Wild conductors of the Jacobians]\label{cor:D}
Let $p$ be an odd prime and $J=\Jac C^{(p)}_{a,b}$, of dimension $(p-1)/2$.
\begin{enumerate}
\item $\Sw_p(J)$ takes every value in $\{0,1,\dots,p\}$; the maximum $p$ occurs exactly in case $p$A-t.
\item Along $(1,p^s,1+p^s)$, $1\le s\le p$, the conductor decays linearly: $\Sw_p(J)=p-s$.
\item For any superelliptic curve $y^q=F(W)$ with $q\ne p$ prime, $\Sw_p(\Jac)=(q-1)\Sw_p(\rho_E)$ (Proposition~\ref{prop:superelliptic}).
\end{enumerate}
\end{introcor}

Section~\ref{ss:conditional} records what Corollary~\ref{cor:C} gives under an explicit effective $abc$ hypothesis taken from a recent unrefereed preprint \cite{OAI-abc,OAI-vojta}; nothing else depends on it.

\subsection{Relation to other work}\label{ss:related}
\emph{Roulleau.} Our results are complementary to \cite{Roulleau}: we do not address the global equivalence, but build the local mechanism (vertical defect and conservation law) and work out the full $p$-adic dictionary for $\varphi_p$.

\emph{Specialisation of covers.} For tame specialisation, Beckmann \cite{Beckmann} (over $\PP^1$) and Conrad \cite{Conrad} (regular models) determine the inertia of the fibre outside finitely many primes. Theorem~\ref{thm:B} gives a budget identity at wild primes for arbitrary covers; it recovers the tame orbit count outside a finite exceptional set and isolates a nonnegative index defect, without determining the wild inertia group itself.

\emph{Wild conductors of curves.} For hyperelliptic curves over $p$-adic fields ($p\ne2$), the cluster-picture theory of Dokchitser--Dokchitser--Maistret--Morgan \cite{DDMM} expresses the wild conductor in terms of the Galois action on the roots; Proposition~\ref{prop:superelliptic} is a self-contained superelliptic version used only as a bridge. Spencer \cite[Thm.~1.1]{Spencer} treats simply branched degree-$n$ covers in the regime $p>n$; our family is in the opposite, fully wild regime $p=\deg$, where $\varphi_p$ lifts Frobenius (Appendix~\ref{app:quintic} contrasts a quintic Belyi map that is wild at $p<\deg$).

\emph{Arithmetic surfaces and logarithmic structures.} The defect $V_\varphi$ belongs to the circle of ideas of Kato's logarithmic structures \cite{Kato}, Bloch's conductor formula \cite{Bloch} and the discriminant--conductor relations of Ogg, Saito and Liu \cite{Saito,Silverman-AT,Liu-g2}. The congruence $\delta\lambda\equiv\lambda(\lambda+1)$ on $F_0$ is in the spirit of Buium's arithmetic differential equations \cite{Buium}, though only first-order information (one equation on $W_2(\Fp)$) is used.

\emph{Organisation.} Section~\ref{sec:local} collects local algebra. Section~\ref{sec:defect} proves Theorems~\ref{thm:A} and~\ref{thm:B}. Sections~\ref{sec:geometry} and~\ref{sec:arithmetic} establish the two sides of the dictionary. Section~\ref{sec:proof} proves the Main Theorem and classifies equality cases; Section~\ref{sec:applications} proves Corollaries~\ref{cor:C} and~\ref{cor:D} and treats $p=3$ and $p=5$. Appendix~\ref{app:quintic} contrasts a quintic Belyi map, and Appendix~\ref{app:sage} summarises the computer verification.

\emph{Computational checks.} The SageMath script \texttt{verify\_trinomial\_belyi.sage} (using PARI/GP \cite{PARI} through Sage \cite{Sage}) runs 135 independent checks, all passing: the discriminant \eqref{eq:disc} for odd $n\le9$; the resolution data of Proposition~\ref{prop:resolution} for all $p<24$; every entry of Table~\ref{tab:classification} on random triples for $p\in\{3,5,7,11\}$; the Fermat-quotient criteria for $p\le13$; the identity $\Sw_3(E_{a,b})=\Sw_3(\rho_{E_3})$ against PARI's Tate algorithm; and all numerical claims of Section~\ref{sec:applications} and Appendix~\ref{app:quintic}. See Appendix~\ref{app:sage}.

%======================================================================
\section{Local algebra}\label{sec:local}
%======================================================================

Throughout this section $K/\Qp$ is a finite extension with ring of integers $\cO_K$, uniformiser $\pi$, residue field $k$ and normalised valuation $v_\pi$. For a monic separable $G\in\cO_K[W]$ of degree $n$ put
\[
E=K[W]/(G)\cong\prod_wL_w,\qquad A=\cO_K[W]/(G),\qquad B=\prod_w\cO_{L_w},\qquad \ell(A)=\length_{\cO_K}(B/A).
\]
Since the change-of-basis matrix enters the trace form twice, $v_\pi(\Disc A)=v_\pi(\Disc B)+2\ell(A)$.

\subsection{Conductors and the Milnor--Jung index}

\begin{lemma}[Artin and Swan conductors {\cite[Ch.~III, IV, VI]{Serre-LF}}]\label{lem:conductors}
Let $E=\prod_wL_w$ be finite \'etale over $K$, with ramification indices $e_w$, residue degrees $f_w$ and different exponents $d_w=v_{L_w}(\mathfrak D_{L_w/K})$, and let $\rho_E$ be its permutation representation. Then
\[
\Art(\rho_E)=\sum_wf_wd_w,\qquad \dim\rho_E-\dim\rho_E^{I_K}=\sum_wf_w(e_w-1),\qquad \Sw(\rho_E)=\sum_wf_w(d_w-e_w+1).
\]
Moreover $e_w-1\le d_w\le e_w-1+e_wv_K(e_w)$, with equality on the left if and only if $p\nmid e_w$.
\end{lemma}

In particular $\dim\rho_E^{I_K}=\sum_wf_w$ is the number of inertia orbits on the roots, and $\Sw(\rho_E)=v_\pi(\Disc B)-n+\sum_wf_w$.

\begin{lemma}[Milnor--Jung]\label{lem:MJ}
For integers $e,v\ge1$ the integer
\[
\varepsilon(e,v)=\frac{(e-1)v-e+\gcd(e,v)}{2}=\sum_{k=1}^{e-1}\Bigl\lfloor\frac{kv}{e}\Bigr\rfloor\in\Z_{\ge0}
\]
is the $\delta$-invariant of the plane curve germ $u^e=t^v$. It vanishes if $e=1$ or $v=1$, and $\varepsilon(e,v+e)=\varepsilon(e,v)+\binom e2$.
\end{lemma}

\subsection{A normalisation bound}
The following theorem is the algebraic source of the nonnegativity in Theorem~\ref{thm:B}. It needs no regularity hypothesis on the normalisation.

\begin{theorem}[Two-step normalisation bound]\label{thm:twostep}
Let $R=\cO_K[[t]]$ and let $A$ be a reduced finite flat $R$-algebra of rank $n$, generically \'etale, with normalisation $\tA$. Specialise at $t=\pi^vu$ \textup{(}$v\ge1$, $u\in\cO_K^\times$\textup{)}, write $A_P=A/(t-\pi^vu)$, $\tA_P=\tA/(t-\pi^vu)$, and assume $E_P:=A_P\otimes K$ is \'etale with maximal order $B_P$. Let $\{e_j\}$ be the geometric ramification indices of $\tA$ above $t=0$ and $\kappa_D$ the $\delta$-invariant of $A\otimes_RK[[t]]$.
\begin{enumerate}
\item $\tA$ is free of rank $n$ over $R$, and the determinant of $A\hookrightarrow\tA$ factors in $R$ as $\pi^{g_0}t^{\kappa_D}\tilde u(t)$, where $g_0=\length_{R_{(\pi)}}(\tA_{(\pi)}/A_{(\pi)})\ge0$ and $\tilde u(t)$ is divisible by neither $\pi$ nor $t$. Moreover $\tilde u(\pi^vu)\ne0$ and
\[
\ell(A_P)-\ell(\tA_P)=g_0+\kappa_Dv+v_\pi\bigl(\tilde u(\pi^vu)\bigr)\ge\kappa_Dv .
\]
\item There is a canonical $\cO_K$-lattice $\Lambda$ with $\tA_P\subseteq\Lambda\subseteq B_P$ and $\length(\Lambda/\tA_P)=\sum_j\varepsilon(e_j,v)$. Consequently
\[
\gamma:=\ell(A_P)-\kappa_Dv-\sum_j\varepsilon(e_j,v)=g_0+v_\pi\bigl(\tilde u(\pi^vu)\bigr)+\length_{\cO_K}(B_P/\Lambda)\ge0 .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) The ring $R$ is a two-dimensional regular complete local ring, hence excellent and a UFD. Since $A$ is reduced and generically \'etale, $\tA$ is a finite $R$-module and a finite product of two-dimensional normal local domains. Each factor satisfies Serre's $(S_2)$, so $\operatorname{depth}_R\tA=2$, and by Auslander--Buchsbaum $\tA$ is free. Likewise $A$ is finite flat over the local ring $R$, hence free.

In the UFD $R$ the elements $\pi$ and $t$ are non-associate primes. Extracting them from $D(t):=\det(A\hookrightarrow\tA)\ne0$ gives $D(t)=\pi^{g_0}t^{\kappa_D}\tilde u(t)$ with $\pi\nmid\tilde u$, $t\nmid\tilde u$ (note that $\tilde u$ need not be a unit, e.g.\ $\tilde u=\pi+t$). Localising at $(\pi)$ gives $g_0=\length(\tA_{(\pi)}/A_{(\pi)})$. Localising at $(t)$ gives the DVR $R_{(t)}$ with residue field $K$ and completion $K[[t]]$; since $R_{(t)}$ is excellent, completion preserves normality, so the exponent of $t$ is $\length_{K[[t]]}(\tA\otimes K[[t]]/A\otimes K[[t]])=\kappa_D$.

Let $\mathfrak q=(t-\pi^vu)$, with residue field $K$. Since $A_\mathfrak q$ is finite flat over the DVR $R_\mathfrak q$ with \'etale special fibre $E_P$, it is finite \'etale, hence normal: $A_\mathfrak q=\tA_\mathfrak q$, so $D(\pi^vu)\ne0$ and $\tilde u(\pi^vu)\ne0$. Reducing $A\hookrightarrow\tA$ modulo $\mathfrak q$ gives an injection $A_P\hookrightarrow\tA_P$ with cokernel of length $g_0+\kappa_Dv+v_\pi(\tilde u(\pi^vu))$. As $A_P\subseteq\tA_P\subseteq B_P$, this proves (i).

(ii) The height-one primes of $\tA$ containing $t$ are the primes $\mathfrak D_1,\dots,\mathfrak D_r$ above $(t)$, and $\tA_{(t)}$ is a Dedekind extension of $R_{(t)}$ (residue characteristic $0$). Each $\tA_{\mathfrak D_i}$ is a DVR with ramification index $e_i=\ord_{\mathfrak D_i}(t)$ and residue degree $d_i$, $\sum d_ie_i=n$; over $K[[t]]$ each $\mathfrak D_i$ splits into $d_i$ branches of index $e_i$, giving the multiset $\{e_j\}$. For $\alpha\in[0,1]$ put
\[
I_\alpha:=\{h\in\tA:\ \ord_{\mathfrak D_i}(h)\ge\alpha e_i\text{ for all }i\}.
\]
Then $I_0=\tA$, and $I_1=t\tA$ by normality (for $h\in I_1$, $h/t$ is integral at every height-one prime). Put $M_\alpha=\tA/I_\alpha$, a quotient of the free $\cO_K$-module $\tA/t\tA$. It is $\pi$-torsion free, because $\pi$ is a unit in every $\tA_{\mathfrak D_i}$; hence it is free over $\cO_K$. Inverting $\cO_K\smallsetminus\{0\}$ on $M_\alpha$ is the same as localising at $(t)$, and the Chinese Remainder Theorem gives
\[
\operatorname{rk}_{\cO_K}M_\alpha=\sum_id_i\lceil\alpha e_i\rceil=\sum_j\lceil\alpha e_j\rceil .
\]
Let $0=\alpha_0<\dots<\alpha_m<\alpha_{m+1}=1$ be the distinct numbers $k/e_j$. Each graded piece $I_{\alpha_q}/I_{\alpha_{q+1}}$ embeds in the free module $M_{\alpha_{q+1}}$, so it is free, of rank $\#\{(j,k):0\le k<e_j,\ k/e_j=\alpha_q\}$. The filtration of $\tA/t\tA$ therefore splits over $\cO_K$, and lifting bases yields $h_1,\dots,h_n\in\tA$ with $h_s\in I_{\beta_s}$, where $\{\beta_s\}=\{k/e_j:0\le k<e_j\}$ as multisets, whose images form an $\cO_K$-basis of $\tA/t\tA$. By Nakayama they form an $R$-basis of $\tA$, and their images $\bar h_s$ form an $\cO_K$-basis of $\tA_P$.

Write $\beta_s=M/N$. Then $h_s^N/t^M$ has nonnegative order along every $\mathfrak D_i$ and $t$ is a unit elsewhere, so $h_s^N\in t^M\tA$. Specialising, $\bar h_s^N\in\pi^{Mv}B_P$. With $m_s=\lfloor\beta_sv\rfloor$ we get $(\bar h_s/\pi^{m_s})^N\in B_P$, and since $B_P$ is integrally closed in $E_P$, $\bar h_s/\pi^{m_s}\in B_P$. The lattice $\Lambda:=\bigoplus_s\cO_K\,\bar h_s/\pi^{m_s}$ satisfies $\tA_P\subseteq\Lambda\subseteq B_P$ and
\[
\length(\Lambda/\tA_P)=\sum_s\lfloor\beta_sv\rfloor=\sum_j\sum_{k=0}^{e_j-1}\Bigl\lfloor\frac{kv}{e_j}\Bigr\rfloor=\sum_j\varepsilon(e_j,v).
\]
It is canonical: $\Lambda=\sum_{\alpha\in[0,1)}\pi^{-\lfloor\alpha v\rfloor}\bar I_\alpha$, where $\bar I_\alpha$ is the image of $I_\alpha$ in $\tA_P$. (The inclusion $\subseteq$ holds since $h_s\in I_{\beta_s}$; conversely, for $\alpha\in(\alpha_q,\alpha_{q+1}]$ one has $I_\alpha=\sum_{\beta_s\ge\alpha_{q+1}}\cO_Kh_s+t\tA$ and $\lfloor\beta_sv\rfloor\ge\lfloor\alpha v\rfloor$, while for $\alpha\in(\alpha_m,1)$, $\pi^{-\lfloor\alpha v\rfloor}\bar I_\alpha=\pi^{v-\lfloor\alpha v\rfloor}\tA_P\subseteq\Lambda$.) Combining with (i) and $\ell(A_P)=\length(B_P/\Lambda)+\length(\Lambda/\tA_P)+\length(\tA_P/A_P)$ proves (ii).
\end{proof}

\subsection{Superelliptic Jacobians}
The next proposition converts conductors of fibre algebras into conductors of Jacobians. For hyperelliptic curves it is a form of the cluster-picture description \cite{DDMM}; we include a short proof for any prime exponent.

\begin{proposition}\label{prop:superelliptic}
Let $q\ne p$ be primes and $C/K$ the smooth projective curve $y^q=F(W)$, with $F\in K[W]$ separable of degree $n\ge3$, and put $E=K[W]/(F)$. Then
\[
\Sw_K(\Jac C):=\Sw_K\bigl(H^1_{\mathrm{\acute et}}(C_{\bar K},\Q_\ell)\bigr)=(q-1)\Sw_K(\rho_E)\qquad(\ell\ne p).
\]
If $p=q$, a wild twist $y^q=dF(W)$ leaves $E$ unchanged but can change $\Sw_K(\Jac C)$.
\end{proposition}

\begin{proof}
Let $J=\Jac C$ and take $\ell=q$. Since $q\ne p$, $K(\zeta_q)/K$ is unramified and inertia fixes $\mu_q$. The automorphism $\sigma\colon(W,y)\mapsto(W,\zeta_qy)$ commutes with $I_K$ and makes $T_q(J)$ free of rank $r$ over $\cO=\Z_q[\zeta_q]$, with uniformiser $\lambda=1-\zeta_q$, where $r=n-1$ if $q\nmid n$ and $r=n-2$ if $q\mid n$. The kernel of $\mathrm{GL}_r(\cO)\to\mathrm{GL}_r(\F_q)$ is pro-$q$, so the image of wild inertia $P_K$ is a finite $p$-group.

Let $\mathcal R$ be the roots of $F$ and $R_\alpha=(\alpha,0)$. As in Poonen--Schaefer \cite[\S6]{PoonenSchaefer}, there is an $I_K$-equivariant isomorphism
\[
J[\lambda]\cong\begin{cases}\F_q[\mathcal R]/\F_q\mathbf 1,&q\nmid n,\\ \F_q[\mathcal R]^0/\F_q\mathbf 1,&q\mid n,\end{cases}\qquad \mathbf 1=\sum_\alpha[\alpha],
\]
given by $[\alpha]\mapsto[R_\alpha-\infty]$ if $q\nmid n$, and by $\sum c_\alpha[\alpha]\mapsto[\sum\tilde c_\alpha R_\alpha]$ for integer lifts with $\sum\tilde c_\alpha=0$ if $q\mid n$. These classes lie in $J[\lambda]=\ker(1-\sigma)$ because $\sigma$ fixes each $R_\alpha$, and $q(R_\alpha-R_\beta)=\operatorname{div}\bigl((W-\alpha)/(W-\beta)\bigr)$ makes the map well defined. A divisor supported on the ramification points is principal only if it is the divisor of an eigenfunction $y^kg(W)$, which forces all multiplicities to be congruent mod $q$; so the kernel is $\F_q\mathbf 1$, and comparing dimensions gives the isomorphism.

For $u>0$ let $H_u$ be the image of $G_K^u$ in $\Aut_\cO T_q(J)\times\mathrm{Sym}(\mathcal R)$, a finite $p$-group. The idempotent $e_{H_u}=|H_u|^{-1}\sum_{h\in H_u}h$ splits $T_q(J)$, so
\[
\operatorname{codim}_{\Q_q}V_q(J)^{G_K^u}=(q-1)\operatorname{codim}_{\F_q}J[\lambda]^{H_u}.
\]
Taking $H_u$-invariants is exact on $\F_q[H_u]$-modules and $H_u$ acts trivially on $\F_q\mathbf 1$ and on $\F_q[\mathcal R]/\F_q[\mathcal R]^0$, so $\operatorname{codim}J[\lambda]^{H_u}=n-\#(\mathcal R/H_u)=\operatorname{codim}\rho_E^{G_K^u}$. Integrating over $u>0$ gives the formula. For the last assertion, a $q$-th twist changes the curve by the Kummer character of $d$, which is tame if $p\ne q$ and can be wild if $p=q$.
\end{proof}

For $q=2$ and odd $p$ we get $\Sw_p(\Jac C^{(n)}_{a,b})=\Sw_p(\rho_{E_p})$, used in part~(II) of the Main Theorem. For $n=3$ this was checked numerically against PARI's implementation of Tate's algorithm (Appendix~\ref{app:sage}).

%======================================================================
\section{The vertical defect and the conservation law}\label{sec:defect}
%======================================================================

\subsection{Set-up}\label{ss:setup}
Let $\varphi\colon Y\to X$ be a finite separable morphism of degree $n$ between smooth projective geometrically integral curves over a number field $K$, with $D_X\supseteq\mathrm{Branch}(\varphi)$ and $D_Y$ as in \eqref{eq:logcrepant}. Fix regular proper flat models $\cX,\cY$ over $\cO_K$ and $\tphi\colon\cY\to\cX$ extending $\varphi$. Let $\cD_X,\cD_Y$ be the Zariski closures, and $\tD_Y=(\tphi^{-1}\cD_X)_{\mathrm{red}}$ (it agrees with $\cD_Y$ away from contracted vertical components over $\cD_X$). A prime $\mathfrak p$ is a \emph{smooth log-pair prime} if $\cX$ is smooth and $\cD_X$ is \'etale over $\cO_{K,\mathfrak p}$. Let $\Sbad(\tphi)$ be the finite set of primes at which this fails, or $\tphi$ is not finite, or the fibre of $\cY$ is non-reduced or has an inseparable dominating component, or the boundary ramification is wild.

Let $P\in(X\smallsetminus D_X)(K)$, $Q\in\varphi^{-1}(P)$, $F=K(Q)$, with sections $\sigma_P,\sigma_Q$ and $\pi_F\colon\Spec\cO_F\to\Spec\cO_K$. Put $B_P=(\sigma_P^{-1}\cD_X)_{\mathrm{red}}$, $B_Q=(\sigma_Q^{-1}\tD_Y)_{\mathrm{red}}=(\pi_F^{-1}B_P)_{\mathrm{red}}$ and, using logarithmic differentials \cite{Kato},
\[
W_{\varphi,F}=\operatorname{div}\Fitt_0\,\Omega^1_{(\Spec\cO_F,B_Q)/(\Spec\cO_K,B_P)} .
\]
Let $d_F=\log|\Disc F|/[F:\Q]$, $\tdeg_F=\deg/[F:\Q]$ (with $\deg\sum c_w[w]=\sum c_w\log Nw$), and let $N_F^{(1)}(\cD,Q)$ be the truncated counting function, summing $\log Nw/[F:\Q]$ once over each finite place in the support of $\sigma_Q^*\cD$. For a hermitian line bundle $\mathcal L$ and a rational section $s$ regular and nonvanishing at $P$, we use
\begin{equation}\label{eq:height}
h_{\mathcal L}(P):=\frac1{[K:\Q]}\Bigl(\sum_{\mathfrak p\nmid\infty}\ord_\mathfrak p(\sigma_P^*\operatorname{div}s)\log N\mathfrak p-\sum_{\tau\colon K\hookrightarrow\mathbb C}\log\|s(P)\|_\tau\Bigr).
\end{equation}
We metrise $\omega_{\cX/\cO_K}(\cD_X)$ at infinity and give $\omega_{\cY/\cO_K}(\cD_Y)$ the metric pulled back via $\iota_\varphi$; $h_\cX,h_\cY$ are the resulting log-canonical heights.

\subsection{Arithmetic log Riemann--Hurwitz}

\begin{theorem}[Full form of Theorem~\ref{thm:A}]\label{thm:A-full}
Let $\tphi\colon\cY\to\cX$ be as in \S\ref{ss:setup}.
\begin{enumerate}
\item The isomorphism \eqref{eq:logcrepant} determines a unique vertical Cartier divisor $V_\varphi$ supported over $\Sbad(\tphi)$ with $\omega_{\cY/\cO_K}(\cD_Y)\cong\tphi^*\omega_{\cX/\cO_K}(\cD_X)\otimes\cO_\cY(V_\varphi)$.
\item At a smooth log-pair prime of residue characteristic $p$, every vertical component $\Gamma$ of multiplicity $m_\Gamma$ satisfies $\ord_\Gamma V_\varphi\ge m_\Gamma-1\ge0$. If $\Gamma$ is not contracted, equality holds iff $p\nmid m_\Gamma$ and $\tphi|_{\Gamma_{\mathrm{red}}}$ is separable. If $\Gamma$ is contracted into $\cD_X$, write $u_\Gamma t_\Gamma^{m_\Gamma}=\pi$ and $\tphi^*x=t_\Gamma^{a}u$ in local coordinates $(y,t_\Gamma)$ at a general point of $\Gamma$ ($x$ a local equation of $\cD_X$); then equality holds iff $m_\Gamma\bar u_\Gamma(\bar u'_y/\bar u)-a\bar u'_{\Gamma,y}\not\equiv0$ in $k(\Gamma)$. If $\Gamma$ is contracted to a closed point of $\cX_\mathfrak p\smallsetminus\cD_X$, then $\ord_\Gamma V_\varphi\ge m_\Gamma$.
\item One has
\begin{equation}\label{eq:RH}
h_\cY(Q)-N_F^{(1)}(\tD_Y,Q)-d_F=h_\cX(P)-N^{(1)}_K(\cD_X,P)-d_K+\tdeg_F\bigl(\sigma_Q^*V_\varphi-W_{\varphi,F}\bigr),
\end{equation}
where $W_{\varphi,F}=K_{F/K}+B_Q-\pi_F^*B_P$. Writing $\tdeg_FW_{\varphi,F}=\sum_\mathfrak p\eta_\mathfrak p(F)\log N\mathfrak p/[K:\Q]$, the number $[F:K]\eta_\mathfrak p(F)$ is the Swan conductor of the permutation representation of $F\otimes_KK_\mathfrak p$ if $\mathfrak p\in B_P$, and its Artin conductor otherwise.
\item Suppose $\mathfrak p$ is a smooth log-pair prime and $\sigma_Q(w)$ is a smooth point of a reduced non-contracted component meeting no other component, with coordinate $y$ along it and $y_Q=y(\sigma_Q(w))$. If $\mathfrak p\in B_P$, assume moreover that $\cD_Y$ meets that component transversally with $\tphi^*x=y^eu(y)$, $u\in\widehat\cO^{\mathrm{ur}}_{K,\mathfrak p}[[y]]^\times$, and that $v_w(y_Qu'(y_Q)/u(y_Q))>v_w(e)$ \textup{(}e.g.\ $e\mid u'_y$\textup{)}. Then
\begin{equation}\label{eq:ivbound}
0\le\ord_wW_{\varphi,F}\le(\sigma_Q\cdot V_\varphi)_w .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Since $\cX,\cY$ are regular, the log-canonical sheaves are invertible \cite[\S6.4]{Liu}. On the generic fibre, \eqref{eq:logcrepant} gives a nowhere-vanishing rational section $s_\varphi$ of $\omega_{\cY}(\cD_Y)\otimes\tphi^*\omega_\cX(\cD_X)^{-1}$; put $V_\varphi=\operatorname{div}(s_\varphi)$. By (ii), $\ord_\Gamma V_\varphi=0$ for vertical $\Gamma$ off $\Sbad(\tphi)$.

(ii) Let $q\in\Gamma$ be a general closed point. After an unramified base change, $\widehat\cO_{\cY,q'}\cong R'[[y,t_\Gamma]]/(u_\Gamma t_\Gamma^{m_\Gamma}-\pi)$. Differentiating the relation gives $\partial_{t_\Gamma}=t_\Gamma^{m_\Gamma-1}(m_\Gamma u_\Gamma+t_\Gamma u'_{\Gamma,t})$ and $\partial_y=t_\Gamma^{m_\Gamma}u'_{\Gamma,y}$. Let $\omega^{\mathrm{can}}$ be the dualising generator and $g=\tphi^*x$. Since $\cD_Y$ is horizontal, $\omega^{\mathrm{can}}$ generates $\omega_\cY(\cD_Y)$ at $q$. If $\tphi(q)\notin\cD_X$,
\[
\tphi^*dx=t_\Gamma^{m_\Gamma-1}\bigl[g'_y(m_\Gamma u_\Gamma+t_\Gamma u'_{\Gamma,t})-t_\Gamma g'_tu'_{\Gamma,y}\bigr]\omega^{\mathrm{can}},
\]
and the bracket reduces mod $t_\Gamma$ to $m_\Gamma\bar u_\Gamma\bar g'_y$. If $\Gamma$ is contracted outside $\cD_X$, $\bar g$ is constant, so $\ord_\Gamma V_\varphi\ge m_\Gamma$. If $\Gamma$ is contracted into $\cD_X$, write $g=t_\Gamma^au$ and compute $\tphi^*(dx/x)$ the same way; the bracket reduces to $m_\Gamma\bar u_\Gamma(\bar u'_y/\bar u)-a\bar u'_{\Gamma,y}$. In all cases $\ord_\Gamma V_\varphi\ge m_\Gamma-1$, with equality iff the reduction is nonzero.

(iii) Let $s$ be a rational section of $\omega_\cX(\cD_X)$, regular and nonvanishing at $P$, and $s'=\iota_\varphi(\tphi^*s)$. By (i), $\operatorname{div}(s')=\tphi^*\operatorname{div}(s)+V_\varphi$, hence $\sigma_Q^*\operatorname{div}(s')=\pi_F^*\sigma_P^*\operatorname{div}(s)+\sigma_Q^*V_\varphi$. The finite contributions of $\pi_F^*\sigma_P^*\operatorname{div}(s)$ and $\sigma_P^*\operatorname{div}(s)$ agree after normalisation (by $\sum_{w\mid\mathfrak p}e_wf_w=[F:K]$), and so do the archimedean ones, because $\|s'(Q)\|_\tau=\|s(P)\|_{\tau|_K}$. Substituting into \eqref{eq:height},
\begin{equation}\label{eq:heightdiff}
h_\cY(Q)-h_\cX(P)=\tdeg_F(\sigma_Q^*V_\varphi).
\end{equation}
Next we compute $W_{\varphi,F}$ at $w\mid\mathfrak p$. If $\mathfrak p\notin B_P$, the log structures are trivial at $w$ and $\ord_wW_{\varphi,F}=d_w=\ord_wK_{F/K}$. If $\mathfrak p\in B_P$, pass to $R'=\widehat\cO^{\mathrm{ur}}_{K,\mathfrak p}$; a uniformiser $\pi_w$ satisfies an Eisenstein equation $E(T)=T^{e_w}+\pi_\mathfrak pH(T)$ with $H(\pi_w)$ a unit. By \cite[\S1.7]{Kato}, the log differentials are generated by $d\log\pi_w$ subject to $d\log\pi_\mathfrak p=0$, and from $\pi_\mathfrak p=-\pi_w^{e_w}H(\pi_w)^{-1}$,
\[
d\log\pi_\mathfrak p=-\frac{\pi_wE'(\pi_w)}{\pi_\mathfrak pH(\pi_w)}\,d\log\pi_w .
\]
The coefficient has valuation $1+v_w(E'(\pi_w))-e_w=d_w-e_w+1$. Thus $W_{\varphi,F}=K_{F/K}+B_Q-\pi_F^*B_P$. Taking $\tdeg_F$, using the tower formula $\tdeg_FK_{F/K}=d_F-d_K$, $\tdeg_FB_Q=N_F^{(1)}(\tD_Y,Q)$ and $\tdeg_F\pi_F^*B_P=N_K^{(1)}(\cD_X,P)$, and subtracting from \eqref{eq:heightdiff} gives \eqref{eq:RH}. The interpretation of $\eta_\mathfrak p$ follows from Lemma~\ref{lem:conductors}.

(iv) Let $R=\widehat\cO^{\mathrm{ur}}_{K,\mathfrak p}$. By hypothesis $\widehat\cO_{\cY_R,\sigma_Q(w)}=R[[y]]$. If $\mathfrak p\notin B_P$, choose a local parameter $x$ at $\sigma_P(\mathfrak p)$ cutting out $\sigma_P$ and write $\tphi^*x=g(y)$. As $\Gamma$ is not contracted, $g\not\equiv0\pmod\pi$, so by Weierstrass preparation $g=u\cdot G$ with $u$ a unit and $G$ distinguished. The minimal polynomial $H$ of $y_Q$ divides $G$, so $(\sigma_Q\cdot V_\varphi)_w=v_w(g'(y_Q))\ge v_w(H'(y_Q))\ge d_w=\ord_wW_{\varphi,F}$.

If $\mathfrak p\in B_P$, write $\tphi^*x=y^eu(y)$ with $e=p^ae'$, $p\nmid e'$. Since $p\nmid e'$ and the residue field is algebraically closed, $u$ has an $e'$-th root $v(y)\in R[[y]]^\times$. With $z(y)=y^{p^a}v(y)$ we get $z(y_Q)^{e'}=x(P)$, so $K_1=\widehat K^{\mathrm{ur}}_\mathfrak p(z(y_Q))$ has degree dividing $e'$. Over $\cO_{K_1}$, $y^{p^a}v(y)-z(y_Q)$ has Weierstrass degree $p^a$ and vanishes at $y_Q$, so $v_p(e_w)\le a$. Moreover $\tphi^*(dx/x)=(e+yu'_y/u)\,dy/y$, and the hypothesis gives $(\sigma_Q\cdot V_\varphi)_w=v_w(e)=e_wv_{K_\mathfrak p}(e)$. By Lemma~\ref{lem:conductors},
\[
0\le\ord_wW_{\varphi,F}=d_w-e_w+1\le e_wv_{K_\mathfrak p}(e_w)\le e_wv_{K_\mathfrak p}(e)=(\sigma_Q\cdot V_\varphi)_w.\qedhere
\]
\end{proof}

\subsection{Specialisation along a section}\label{ss:specialisation}
Fix $\mathfrak p$ and work over $R=\widehat\cO_{K,\mathfrak p}$ with uniformiser $\pi$. Let $\cH=\sigma_P(\Spec R)$, $E_P=\prod_wL_w$ the fibre algebra with maximal order $B_P$ and $d=v_\pi(\Disc B_P)$. Write $\tphi^*\cH=\cF_P+\cE_P$ (horizontal and vertical parts), and put $I=(\cF_P\cdot V_\varphi)_\mathfrak p$, $A_\cH=H^0(\cF_P,\cO_{\cF_P})$ and $U=\tphi^*\cD_X-\cD_Y$. (We distinguish the fibre algebra $E_P$ from the vertical cycle $\cE_P$.)

\begin{theorem}[Specialisation formula]\label{thm:specialisation}
\begin{enumerate}
\item On any regular model, for any degree and genera,
\[
I=2\ell(A_\cH)+d+(\cF_P\cdot\cE_P)-(\cF_P\cdot U).
\]
\item Let $\cA\to\cX$ be a finite flat order model with generic normalisation $Y$, \'etale over $P$, with specialisation $A_P$. Let $m_x$ be the horizontal discriminant multiplicity at $x\in X$, $h_x=(\cH\cdot\{x\})_\mathfrak p$ for $x\ne P$, and $g_0$ the index length at the generic point of the component $X_0$ of $\cX_\mathfrak p$ meeting $\cH$. Then
\[
I=2\ell(A_P)+d-\sum_xm_xh_x-(\cE_P\cdot V_\varphi)-2g_0 .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) The section $\cH$ meets the smooth locus of $\cX/R$ \cite[Cor.~9.1.32]{Liu}, so locally $\cH=\{t=0\}$ with $dt$ a basis of $\omega_{\cX/R}$. Let $Z$ be a nonempty union of horizontal components of $\tphi^*\cH$, $G=\tphi^*\cH-Z$ and $A_Z=H^0(Z,\cO_Z)$. We claim
\begin{equation}\label{eq:discZ}
v_\mathfrak p(\Disc A_Z)=\bigl(Z\cdot(V_\varphi+U-G)\bigr)_\mathfrak p .
\end{equation}
Pass to $T=\widehat{R^{\mathrm{sh}}}$. At a closed point $z\in Z_T$, $\widehat\cO_{\cY_T,z}\cong T[[y,w]]/(h)$, with dualising generator satisfying $dh\wedge\omega^{\mathrm{can}}=dy\wedge dw$. Locally $Z=\{g=0\}$, $G=\{f=0\}$, $\tphi^*t=gf$, and $\mathbf A:=T[[y,w]]/(g,h)$ is a finite flat complete intersection over $T$. By Theorem~\ref{thm:A-full}(i), $\tphi^*(dt)=\alpha\,\omega^{\mathrm{can}}$ with $\operatorname{div}\alpha=V_\varphi+U$. On the other hand $\tphi^*dt\equiv f\,dg\pmod g$, and wedging with $dh$ gives $\alpha|_Z=-f|_Z\cdot J_0|_Z$, where $J_0=g_yh_w-g_wh_y$. By Scheja--Storch \cite[Satz~3.3, 4.2]{ScStorch} (see also \cite[App.~F]{Kunz}), there is a generator $\eta$ of $\Hom_T(\mathbf A,T)$ with $\Tr_{\mathbf A/T}(a)=\eta(J_0a)$; hence the trace pairing corresponds to multiplication by $J_0$, and $\length_T(\mathbf A/J_0\mathbf A)=v_T(\Disc\mathbf A)$. Taking lengths in $\alpha|_Z=-f|_ZJ_0|_Z$ gives $(Z\cdot(V_\varphi+U))_z=(Z\cdot G)_z+v_T(\Disc\mathbf A)$; summing over $z$ proves \eqref{eq:discZ}.

Taking $Z=\cF_P$ (so $G=\cE_P$) and $v_\mathfrak p(\Disc A_\cH)=d+2\ell(A_\cH)$ gives (i). Applying \eqref{eq:discZ} to a single branch $Z_w\subset\cF_P$ gives the adjunction identity
\begin{equation}\label{eq:adjunction}
f_w(\sigma_w^*V_\varphi)_w=2\ell(A_{Z_w})+f_wd_w+\sum_{w'\ne w}(Z_w\cdot Z_{w'})+\bigl(Z_w\cdot(\cE_P-U)\bigr),
\end{equation}
and summing over $w$ recovers the Hironaka--Rosenlicht splitting $\ell(A_\cH)=\sum_w\ell(A_{Z_w})+\sum_{w<w'}(Z_w\cdot Z_{w'})$. The cycle $\cE_P$ is supported on components contracted to $\cH\cap\cX_\mathfrak p$, so $\tphi^*\cH\cdot\cE_P=0$ and $(\cF_P\cdot\cE_P)=-\cE_P^2\ge0$ by Zariski's lemma \cite[Thm.~9.1.23]{Liu}, with equality iff $\cE_P=0$.

(ii) Let $\eta_0$ be the generic point of the component $X_0$ meeting $\cH$ (unique, of multiplicity one), $R_0=\cO_{\cX,\eta_0}$, $A_0=\cA\otimes R_0$, $B_0$ its normalisation, $g_0=\length(B_0/A_0)$. The fibre $\cY\times_\cX\Spec R_0$ is proper, quasi-finite and normal, hence equals $\Spec B_0$; its closed points are the generic points of the components $\Gamma$ dominating $X_0$, with residue degree $\deg(\tphi|_{\Gamma_{\mathrm{red}}})$. Since $\cD_X,\cD_Y$ are horizontal, Theorem~\ref{thm:A-full}(i) identifies the inverse different of $B_0/R_0$ with $\cO(V_\varphi|_{\Spec B_0})$, so
\[
v_{R_0}(\Disc B_0)=\sum_{\Gamma\to X_0}\deg(\tphi|_{\Gamma_{\mathrm{red}}})\ord_\Gamma V_\varphi=(\tphi^*\cH\cdot V_\varphi)_\mathfrak p ,
\]
the last equality by the projection formula. Hence $(\tphi^*\cH\cdot V_\varphi)_\mathfrak p=\ord_{X_0}\Delta_{\cA/\cX}-2g_0$. The trace discriminant commutes with base change to $\cH$, so $d+2\ell(A_P)=\sum_{x\ne P}m_xh_x+\ord_{X_0}\Delta_{\cA/\cX}$. Substituting $\tphi^*\cH=\cF_P+\cE_P$ gives (ii).
\end{proof}

\begin{corollary}[Change of index]\label{cor:changeindex}
Let $\kappa_x$ be the total $\delta$-invariant of the order curve above $x$. Then
\[
2\bigl(\ell(A_P)-\ell(A_\cH)\bigr)=2\sum_x\kappa_xh_x+2g_0+\cE_P\cdot(K_{\cY/R}-\cE_P).
\]
\end{corollary}

\begin{proof}
Equate the two expressions of Theorem~\ref{thm:specialisation}. By the projection formula $(\tphi^*\cH\cdot U)_\mathfrak p=\sum_x\bigl(\sum_j(e_{x,j}-1)\bigr)h_x$, and $m_x=2\kappa_x+\sum_j(e_{x,j}-1)$ cancels the ramification terms. Finally $(\cF_P\cdot\cE_P)+\cE_P\cdot(V_\varphi+U)=-\cE_P^2+\cE_P\cdot K_{\cY/R}$, since $V_\varphi+U=K_{\cY/R}-\tphi^*K_{\cX/R}$ and $\tphi^*\omega_{\cX/R}$ is trivial on contracted curves.
\end{proof}

\subsection{The conservation law}\label{ss:conservation}
Suppose $\cH$ meets a rational mark $D$ to order $v\ge1$ in the smooth locus of $\cX/R$, so that the completed local ring at $\cH\cap D$ is $R[[t]]$ with $D=\{t=0\}$ and $t(\cH)=\pi^vu_D$, $u_D\in R^\times$. Let $\{e_j\}$ be the geometric ramification indices above $D$ (including unramified sheets) and $\kappa_D$ the $\delta$-invariant of the order curve above $D$, so that $m_D=\sum_j(e_j-1)+2\kappa_D$. Write the trace discriminant of the order model $\cA$ over $R[[t]]$ as $t^{m_D}\Delta_0(t)$ with $\Delta_0(0)\ne0$, and set
\begin{gather*}
\beta_\mathfrak p=v_\pi\bigl(\Delta_0(\pi^vu_D)\bigr),\qquad
\gamma_{\mathfrak p,D}=\ell(A_P)-\kappa_Dv-\sum_j\varepsilon(e_j,v),\\
\orb_\mathfrak p(D,v)=\sum_j\gcd(e_j,v)-\sum_wf_w .
\end{gather*}
By Lemma~\ref{lem:conductors}, $\sum_wf_w=\dim\rho_{E_P}^{I_\mathfrak p}$ is the number of inertia orbits, so $\orb_\mathfrak p$ compares the orbit count predicted by Abhyankar's lemma with the actual one.

\begin{theorem}[Full form of Theorem~\ref{thm:B}]\label{thm:B-full}
Let $\varphi\colon Y\to X$ be a finite separable cover of degree $n$ of smooth projective curves over $K$, $X$ geometrically integral, $D\in D_X(K)$ a rational mark, and $\cA$ a finite flat order model over $R[[t]]$ with local invariants as above.
\begin{enumerate}
\item \textup{(Local conservation.)} $2\gamma_{\mathfrak p,D}+\Sw_\mathfrak p(\rho_{E_P})+\orb_\mathfrak p(D,v)=\beta_\mathfrak p$.
\item \textup{(Generic vanishing.)} If $\cA$ is the localisation of a fixed global order model $\cA\to\cX$ over $\cO_K$, there is a finite set $\Sexc=\Sexc(\cA,\cX,\cD_X)$, independent of $P$, such that for $\mathfrak p\notin\Sexc$ at which $\cH$ meets a rational mark to order $v\ge1$,
\[
\gamma_{\mathfrak p,D}=\Sw_\mathfrak p(\rho_{E_P})=\orb_\mathfrak p(D,v)=0 .
\]
\item \textup{(Nonnegativity.)} At every prime, $\gamma_{\mathfrak p,D}=g_0+v_\pi(\tilde u(\pi^vu_D))+\length_R(B_P/\Lambda)\ge0$, with $\Lambda$ as in Theorem~\ref{thm:twostep}. In particular $\Sw_\mathfrak p(\rho_{E_P})+\orb_\mathfrak p(D,v)\le\beta_\mathfrak p$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Locally at $\cH\cap D$, $d+2\ell(A_P)=v_\pi(\Disc A_P)=m_Dv+\beta_\mathfrak p$. By Lemma~\ref{lem:MJ}, $m_Dv=2\kappa_Dv+2\sum_j\varepsilon(e_j,v)+n-\sum_j\gcd(e_j,v)$, and by Lemma~\ref{lem:conductors}, $d=n-\sum_wf_w+\Sw_\mathfrak p(\rho_{E_P})$. Substituting, $n$ cancels and (i) follows.

(ii) All terms are additive over connected components of $Y$, so assume $Y$ connected. Let $\psi\colon\widetilde Y\to X$ be the Galois closure, $G$ its group acting on the $n$-element set $\Omega$ of embeddings, $K'$ the algebraic closure of $K$ in $K(\widetilde Y)$ and $G^{\mathrm{geom}}=\Gal(K(\widetilde Y)/K'(X))$. Let $\Sexc$ contain: the primes dividing $|G|$; those ramified in $K'/K$; those where $\cX$ or the normalisation of $\cX_{\cO_{K'}}$ in $K(\widetilde Y)$ is not smooth or $\cD_X$ is not \'etale; those carrying a vertical component of $\Delta_{\cA/\cX}$; and those where a horizontal component of $\operatorname{supp}\Delta_{\cA/\cX}$ other than $\{D\}$ meets $\{D\}$. This set is finite and independent of $P$.

For $\mathfrak p\notin\Sexc$, $\Delta_{\cA/\cX}$ equals $m_D\{D\}$ near $\{D\}_\mathfrak p$, so $\beta_\mathfrak p=0$. Since $p\nmid|G|$, the specialised Galois closure has tame inertia $I_{\tilde w/\mathfrak p}$, so $\Sw_\mathfrak p(\rho_{E_P})=0$. As $\mathfrak p$ is unramified in $K'$, Beckmann's theorem \cite{Beckmann} (for $X=\PP^1$) and Conrad's generalisation \cite{Conrad} show that $I_{\tilde w/\mathfrak p}$ is conjugate to $\langle\sigma^v\rangle$, where $\sigma$ generates geometric inertia above $D$. The $I_{\tilde w/\mathfrak p}$-orbits on $\Omega$ number $\sum_wf_w$ (each $D_{\tilde w}$-orbit, of size $e_wf_w$, splits into $f_w$ inertia orbits), while the cycles of $\sigma$ have lengths $e_j$ and $\sigma^v$ splits an $e_j$-cycle into $\gcd(e_j,v)$ cycles. Hence $\orb_\mathfrak p=0$, and (i) forces $\gamma_{\mathfrak p,D}=0$.

(iii) This is Theorem~\ref{thm:twostep}(ii).
\end{proof}

\begin{remark}[Meaning of the terms]\label{rem:terms}
The term $d$ is the Artin conductor of the fibre; $V_\varphi$ measures excess vertical inseparability, and $I$ is the local intersection of the horizontal strict transform with it. The term $2\ell(A_\cH)$ is twice the arithmetic $\delta$-invariant of $\cF_P$; $-\cE_P^2$ is the self-intersection of the contracted cycle; $\kappa_Dv+\sum_j\varepsilon(e_j,v)$ is the part of the index explained by the horizontal singularity and the contact of $\cH$ with $D$. The index defect $\gamma_{\mathfrak p,D}$ is the remaining, purely arithmetic part. Changing the order model shifts $\beta_\mathfrak p$ and $\gamma_{\mathfrak p,D}$ together; the conservation law holds for every choice.
\end{remark}

%======================================================================
\section{Geometry: the minimal log-resolution of \texorpdfstring{$\varphi_p$}{phi\_p}}\label{sec:geometry}
%======================================================================

\subsection{Belyi data}

\begin{proposition}\label{prop:belyi}
Let $n=2g+1\ge3$ be odd. Then $\varphi_n$ is a Belyi map with branching profiles $(n)$, $(n-1,1)$ and $(2,1^{n-2})$ over $0$, $\infty$ and $-1$, and $\Disc_WF^{(n)}_{a,b}$ is given by \eqref{eq:disc}. The order curve $\{F^{(n)}=0\}$ is smooth above $a=0$ and $c=0$ \textup{(}$\kappa_a=\kappa_c=0$\textup{)}; above $b=0$ it has $\kappa_b=\binom{n-1}2$ and $m_b=n(n-2)$.
\end{proposition}

\begin{proof}
We have $\varphi_n'(w)=-n(n-1)w^{n-1}(w+1)/(nw+n-1)^2$. The critical points are $w=0$ (index $n$, value $0$), $w=\infty$ (index $n-1$, value $\infty$; the simple sheet is $w=-(n-1)/n$) and $w=-1$ (index $2$, value $-1$). Riemann--Hurwitz gives genus $0$, so $\varphi_n$ is a Belyi map \cite{Belyi}. The trinomial discriminant of $W^n+\mathsf AW+\mathsf B$ with $\mathsf A=nab^{n-2}$, $\mathsf B=(n-1)ab^{n-1}$ gives \eqref{eq:disc}. Above $b=0$ the Newton polygon of $W^n+nb^{n-2}W+(n-1)b^{n-1}$ consists of an $(n-1,n-2)$-cusp of $\delta$-invariant $\binom{n-2}2$ (Lemma~\ref{lem:MJ}) and a smooth branch $W\sim-\frac{n-1}nb$ meeting it with multiplicity $n-2$. Hence $\kappa_b=\binom{n-2}2+(n-2)=\binom{n-1}2$ and $m_b=2\kappa_b+(n-2)=n(n-2)$.
\end{proof}

For $n=p$ prime, only the primes dividing $p(p-1)$ are bad for $\tphi_p$; all tame primes $\ell\nmid p(p-1)$ are smooth log-pair primes with $V_{\varphi_p}|_\ell=0$. From now on we work over $\Zp$.

\subsection{The resolution}

\begin{definition}\label{def:minlog}
The \emph{minimal log-resolution} of $\varphi_p\colon\PP^1_{\Qp}\to\PP^1_{\Qp}$ relative to $D_X=\{0,\infty,-1\}$ is a regular proper flat model $\tphi_p\colon\cY\to\PP^1_{\Zp}$ extending $\varphi_p$ such that $\tD_Y\cup\cY_{\Fp,\mathrm{red}}$ is a strict normal crossings divisor, and $\cY$ contains no $\tphi_p$-contracted $(-1)$-curve whose contraction preserves both regularity and this property.
\end{definition}

\begin{proposition}[Minimal log-resolution]\label{prop:resolution}
Let $p$ be odd. Over $\Zp$, $\varphi_p=[-w^p:pw+p-1]$ is base-point free and reduces mod $p$ to the Frobenius $w\mapsto w^p$. Let $F_0$ be the strict transform of the special fibre of $\PP^1_{w,\Zp}$. The minimal log-resolution is obtained as follows.
\begin{enumerate}
\item No blow-up is needed above $\lambda=0$.
\item Above $\lambda=\infty$, one blow-up at $(w^{-1},p)$ produces a $(-1)$-curve $F_\infty$ with $m_{F_\infty}=1$, $\ord_{F_\infty}\tphi_p^*[\infty]=p$ and $F_0\cdot F_\infty=1$.
\item Above $\lambda=-1$, $p-2$ successive blow-ups produce a chain $E_1,\dots,E_{p-2}$ with $m_{E_k}=k$ and $\ord_{E_k}\tphi_p^*[-1]=k+2$. Here $E_k^2=-2$ for $k\le p-3$, $E_{p-2}^2=-1$, $E_k\cdot E_{k+1}=1$, $E_{p-2}\cdot F_0=1$, $\widetilde{[-1]}\cdot E_1=1$ and $Z_{p-2}\cdot E_{p-2}=1$, where $Z_{p-2}$ is the regular horizontal curve cut out by the Eisenstein factor of degree $p-2$ of $\varphi_p^{-1}(-1)$.
\end{enumerate}
The vertical log-canonical defect is
\[
V_{\varphi_p}\big|_p=F_0+\sum_{k=1}^{p-2}(k-1)E_k,\qquad(\tphi_p^*\cH\cdot V_{\varphi_p})_p=p=\beta_p\quad\text{for every section }\cH .
\]
\end{proposition}

\begin{proof}
From $\varphi_p^*(d\lambda/\lambda)=p(p-1)(w+1)\,dw/\bigl(w(pw+p-1)\bigr)$, at the generic point of $F_0$ (where $w\not\equiv0,-1,\infty$) we get $\ord_{F_0}V=v_p(p)=1$. Above $\lambda=0$ the boundary curve $\widetilde{[0]}=\{w=0\}$ is smooth and meets $F_0$ transversally.

Above $\infty$, put $u=1/w$, so $\lambda^{-1}=-u^{p-1}(p+(p-1)u)$. Blowing up $(u,p)$ via $u=pu_1$ gives $\lambda^{-1}=-p^pu_1^{p-1}(1+(p-1)u_1)$, which separates the branches $u_1=0$ and $u_1=-(p-1)^{-1}$ transversally on $F_\infty$, away from $F_0\cap F_\infty=\{u_1=\infty\}$. This gives $m_{F_\infty}=1$, $\ord_{F_\infty}\tphi_p^*[\infty]=p$, $F_\infty^2=-1$, $K\cdot F_\infty=-1$ and $\cD_Y\cdot F_\infty=2$.

Above $-1$, put $w=-1+U$. Then
\[
\lambda+1=\frac{U^2H(U)}{pU-1},\qquad -H(U)=U^{p-2}-\sum_{k=2}^{p-1}(-1)^k\binom pkU^{k-2},
\]
and $-H$ is monic Eisenstein of degree $p-2$. (The factor $U^2$ reflects the ramification index $2$ at $w=-1$.) It cuts out the regular curve $Z_{p-2}$, which meets $\widetilde{[-1]}=\{U=0\}$ with multiplicity $1$ and $F_0$ with multiplicity $p-2$. Blowing up $(U,p)$ gives $E_1$: in the chart $U=p\widetilde U_1$, $E_1=\{p=0\}$ separates $\widetilde{[-1]}=\{\widetilde U_1=0\}$ and $\ord_{E_1}(\lambda+1)=3$. For $k=2,\dots,p-2$ blow up $E_{k-1}\cap F_0$ successively, using charts with $U=U_k$, $p=U_k^kp_k$. Then $m_{E_k}=k$, and the divisorial valuation of $E_k$ is the monomial valuation with $v(U)=1$, $v(p)=k$; it gives
\[
U^2H(U)=U_k^{k+2}\Bigl(\tfrac{p-1}2\,p_k-\tbinom p3\tfrac{U_kp_k}{p}+\dots-U_k^{p-2-k}\Bigr),
\]
so $\ord_{E_k}\tphi_p^*[-1]=k+2$. At $k=p-2$ the curve $Z_{p-2}$ reduces modulo $U_{p-2}$ to $\frac{p-1}2p_{p-2}-1\equiv0$, so it meets $E_{p-2}$ transversally at $p_{p-2}\equiv-2\pmod p$, away from $F_0=\{p_{p-2}=0\}$ and $E_{p-3}=\{p_{p-2}=\infty\}$.

\emph{Minimality.} $F_0$ is not contracted and $E_1,\dots,E_{p-3}$ are $(-2)$-curves. Contracting $F_\infty$ makes the two branches of $\widetilde{[\infty]}$ collide on $F_0$; contracting $E_{p-2}$ makes three components of $\tD_Y\cup\cY_{\Fp,\mathrm{red}}$ pass through one point ($E_{p-3},F_0,Z_{p-2}$ for $p\ge5$; $\widetilde{[-1]},F_0,Z_1$ for $p=3$). So $\cY$ is minimal.

\emph{The defect.} Write $V|_p=F_0+v_\infty F_\infty+\sum_kv_kE_k$. Since $\tphi_p^*(K_{\PP^1}+D_X)\cdot\Gamma=0$ on contracted $\Gamma$, adjunction gives $V\cdot\Gamma=(K_{\cY/\Zp}+\cD_Y)\cdot\Gamma$ with $K\cdot\Gamma=-2-\Gamma^2$. The pairs $(K\cdot\Gamma,\cD_Y\cdot\Gamma)$ are: $(-1,2)$ on $F_\infty$, giving $v_\infty=0$; for $p=3$, $(-1,2)$ on $E_1$, giving $v_1=0$; for $p\ge5$, $(0,1)$ on $E_1$, $(0,0)$ on $E_k$ ($2\le k\le p-3$), and $(-1,1)$ on $E_{p-2}$. For $p\ge5$ this is the linear system
\[
-2v_1+v_2=1,\qquad v_{k-1}-2v_k+v_{k+1}=0\ (2\le k\le p-3),\qquad 1+v_{p-3}-v_{p-2}=0,
\]
whose matrix is the (negative definite) intersection matrix of the chain; its unique solution is $v_k=k-1$. Finally $\tphi_p^*\cH\cdot\Gamma=0$ for contracted $\Gamma$, so $(\tphi_p^*\cH\cdot V)_p=\deg(\tphi_p|_{F_0})=p$, and $\beta_p=v_p\bigl(p^p(p-1)^{p-1}\bigr)=p$ by \eqref{eq:disc}.
\end{proof}

For later use we record the intersection matrix: $F_0^2=-(p-1)$ (since the full fibre $F_0+F_\infty+\sum_kkE_k$ is numerically trivial), $F_\infty^2=-1$, and the chain as above. All entries of Proposition~\ref{prop:resolution}, including the solution $v_k=k-1$, were checked by computer for $p<24$ (Appendix~\ref{app:sage}).

\begin{corollary}\label{cor:equality-resolution}
Every $\Gamma\in\{F_\infty,E_1,\dots,E_{p-2}\}$ attains $\ord_\Gamma V_{\varphi_p}=m_\Gamma-1$. The Frobenius component is the unique component with strict inequality: $\ord_{F_0}V=1>0=m_{F_0}-1$, because $\tphi_p|_{F_0}$ is inseparable.
\end{corollary}

\begin{proof}
Compare Proposition~\ref{prop:resolution} with Theorem~\ref{thm:A-full}(ii).
\end{proof}

\subsection{Where a section meets the special fibre}

\begin{proposition}[The geometric budget]\label{prop:budget}
Let $a+b=c$ be coprime with $abc\ne0$, $P=[a:b]$, $s=v_p(b)$, $m=v_p(c)$. Then
\[
\cE_P=\begin{cases}0,&p\nmid bc,\\ \min(s,p)\,F_\infty,&p\mid b,\\ \sum_{k=1}^{p-2}\min(k+2,mk)\,E_k,&p\mid c,\end{cases}\qquad
(\cE_P\cdot V)_p=\begin{cases}0,&p\nmid bc,\\ \min(s,p),&p\mid b,\\ \min(m,3),&p\mid c,\end{cases}
\]
and hence $I_p=p-(\cE_P\cdot V)_p$ is as stated in the Main Theorem.
\end{proposition}

\begin{proof}
If $p\nmid bc$ the section meets the special fibre at a point where no blow-up occurred, so $\cE_P=0$. If $p\mid b$, write $\lambda^{-1}=p^su_b$. In the chart $u=pu_1$,
\[
\tphi_p^*(\lambda^{-1}-p^su_b)=-p^pu_1^{p-1}\bigl(1+(p-1)u_1\bigr)-p^su_b ,
\]
so $\cE_P=\min(s,p)F_\infty$ (for $s=p$ the initial form $-u_1^{p-1}(1+(p-1)u_1)-\bar u_b$ is nonzero) and $(\cE_P\cdot V)_p=\min(s,p)(F_\infty\cdot F_0)=\min(s,p)$.

Let $p\mid c$, i.e.\ $\lambda+1=p^mu_c$. Along $E_k$, $\ord\tphi_p^*(\lambda+1)=k+2$ and $\ord(p^mu_c)=mk$. In the monomial description of the proof of Proposition~\ref{prop:resolution}, the initial forms of the two terms are polynomials in $p_k$ with different monomials, so they never cancel, and $\ord_{E_k}\bigl(\tphi_p^*(\lambda+1)-p^mu_c\bigr)=\min(k+2,mk)$. (Explicitly, in the only coincidences $k+2=mk$, namely $(m,k)=(3,1)$ and $(2,2)$, the leading coefficients are $\frac12\widetilde U_1^2-\bar u_c$, resp.\ $\widetilde U_1^3-\widetilde U_1^2-\bar u_c$ for $p=3$, and $\frac12p_2-\bar u_cp_2^2$, all nonzero.) Intersecting $\cE_P=\sum c_kE_k$ with $V|_p=F_0+\sum(k-1)E_k$:
\begin{itemize}[leftmargin=*]
\item $m=1$, $p\ge5$: $c_k=k$, so $\cE_P\cdot E_k=0$ for $k\le p-3$, $\cE_P\cdot E_{p-2}=-1$, $\cE_P\cdot F_0=p-2$; hence $(\cE_P\cdot V)_p=1$.
\item $m=2$, $p\ge5$: $c_1=2$, $c_k=k+2$ for $k\ge2$, so $\cE_P\cdot E_2=\cE_P\cdot E_{p-2}=-1$, the other $\cE_P\cdot E_k=0$, $\cE_P\cdot F_0=p$; hence $(\cE_P\cdot V)_p=2$.
\item $m\ge3$, $p\ge5$: $c_k=k+2$, so $\cE_P\cdot E_1=-2$, $\cE_P\cdot E_{p-2}=-1$, $\cE_P\cdot F_0=p$; hence $(\cE_P\cdot V)_p=3$.
\end{itemize}
For $p=3$ the chain is $E_1$ alone and $(\cE_P\cdot V)_3=\min(m,3)$. Finally $I_p=(\tphi_p^*\cH\cdot V)_p-(\cE_P\cdot V)_p=p-(\cE_P\cdot V)_p$.
\end{proof}

\begin{remark}[Saturation]\label{rem:saturation}
For $p\mid c$ the cycle $\cE_P$ always involves the whole chain, but its pairing with $V$ saturates at $3=\ord_{E_1}\tphi_p^*[-1]$: from depth $m=3$ on, $\cE_P=\sum(k+2)E_k$ is the full pullback of $[-1]$ along the chain. This is the stabilisation of $I_p$ visible in Table~\ref{tab:dictionary}.
\end{remark}

%======================================================================
\section{Arithmetic: the \texorpdfstring{$p$}{p}-adic fibres of \texorpdfstring{$\varphi_p$}{phi\_p}}\label{sec:arithmetic}
%======================================================================

Throughout, $p$ is odd, $(a,b,c)$ is a coprime triple with $a+b=c$, $abc\ne0$, $r=v_p(a)$, $s=v_p(b)$, $m=v_p(c)$, and $E_p=\Qp[W]/(F^{(p)}_{a,b})$. When $p\nmid b$, $\lambda=a/b\in\Zp$ and $E_p\cong\Qp[w]/(f_\lambda)$ with
\[
f_\lambda(w)=w^p+p\lambda w+(p-1)\lambda,\qquad f_\lambda(w)=0\iff\lambda=\varphi_p(w).
\]

\subsection{Two local lemmas}

\begin{lemma}[Fermat quotients]\label{lem:fermat}
For $x,y\in\Z_p^\times$ and $t\in\Zp$, modulo $p$:
\begin{enumerate}
\item $q_p(xy)\equiv q_p(x)+q_p(y)$ and $q_p(x+pt)\equiv q_p(x)-t/x$; in particular $q_p(x)\bmod p$ depends only on $x\bmod p^2$;
\item $q_p(1-p)\equiv1$;
\item $x\bmod p^2$ is a $p$-th power in $(\Z/p^2)^\times$ iff $q_p(x)\equiv0$;
\item if $z\equiv z'\pmod p$ then $z^p\equiv z'^p\pmod{p^2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Binomial expansion mod $p^2$: $(x+pt)^{p-1}\equiv x^{p-1}-ptx^{p-2}$, $(1-p)^{p-1}\equiv1+p$, and $(\Z/p^2)^{\times p}=\ker(x\mapsto x^{p-1})$ has order $p-1$.
\end{proof}

The next lemma says that a Kummer-type degree-$p$ extension of $\Qp$ is maximally wild unless the unit is perturbed at low depth.

\begin{lemma}[Perturbed Kummer extensions]\label{lem:kummer}
Let $L/\Qp$ be totally ramified of degree $p$, with a uniformiser $\rho$ satisfying $\rho^p=pu(1+\nu)$, $u\in\Z_p^\times$, $\nu\in\mathfrak m_L$. Put $j=v_L(\nu)$ (if $j=p$, absorb the leading term of $\nu$ into $u$ to reduce to $j>p$). Then
\[
d(L)=\begin{cases}2p-1,&j>p,\\ p+j-1,&1\le j<p,\end{cases}\qquad
\Sw(\rho_L)=\begin{cases}p,&j>p,\\ j,&1\le j<p.\end{cases}
\]
\end{lemma}

\begin{proof}
Write $pu\nu=\sum_{k=0}^{p-1}c_k\rho^k$ with $c_k\in\Zp$. The minimal polynomial of $\rho$ is the Eisenstein polynomial $g(X)=X^p-pu-\sum_kc_kX^k$, and $d(L)=v_L(g'(\rho))$. The valuations $v_L(c_k\rho^k)=pv_p(c_k)+k$ are pairwise distinct, so their minimum is $v_L(pu\nu)=p+j$. In $g'(\rho)=p\rho^{p-1}-\sum_kkc_k\rho^{k-1}$ we have $v_L(p\rho^{p-1})=2p-1$ and $v_L(kc_k\rho^{k-1})=pv_p(c_k)+k-1\ge p+j-1$. If $j>p$, all the latter exceed $2p-1$, so $d(L)=2p-1$. If $j<p$, the minimum $p+j$ is attained only at $k=j$ with $v_p(c_j)=1$, which gives the unique smallest term, of valuation $p+j-1<2p-1$. Finally $\Sw=d-(p-1)$.
\end{proof}

\subsection{The Frobenius component}
This subsection treats the triples with $p\nmid bc$, whose section passes through $F_0$. The reduced special fibre gives $I_p=p$ in every case; the arithmetic is decided at first order.

\begin{proposition}[Case $p$O: $p\nmid abc$]\label{prop:pO}
Let $\lambda\in\Z_p^\times$ with $\lambda\not\equiv-1\pmod p$. The following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the fibre $\varphi_p^{-1}(\lambda)$ has a $\Qp$-rational point;
\item $E_p\cong\Qp\times L$ with $L/\Qp$ totally tamely ramified of degree $p-1$; equivalently $d_p=p-2$ and $\Sw_p(\rho_{E_p})=0$;
\item $\lambda\bmod p^2$ lies in the image of $\varphi_p\colon\PP^1(\Z/p^2)\to\PP^1(\Z/p^2)$;
\item $q_p(\lambda)\equiv-(\lambda+1)\pmod p$, i.e.\ $q_p(a/b)\equiv-c/b\pmod p$;
\item $\delta\lambda\equiv\lambda(\lambda+1)\pmod p$;
\item $p^2\mid a^{p-1}+pab^{p-2}+(p-1)b^{p-1}$.
\end{enumerate}
If these fail, $E_p$ is a totally ramified field of degree $p$ with $d_p=p$ and $\Sw_p(\rho_{E_p})=1$.
\end{proposition}

\begin{proof}
\emph{The image mod $p^2$.} For $w\in\Zp$ with $w\not\equiv0,-1$,
\[
\varphi_p(w)=\frac{w^p}{1-p(w+1)}\equiv w^p\bigl(1+p(w+1)\bigr)\pmod{p^2}.
\]
Since $w^{p(p-1)}\equiv1\pmod{p^2}$, $\varphi_p(w)^{p-1}\equiv1-p(w+1)$, i.e.\ $q_p(\varphi_p(w))\equiv-(w+1)\equiv-(\varphi_p(w)+1)\pmod p$. Hence (c)$\Rightarrow$(d) by Lemma~\ref{lem:fermat}(i). Also (a)$\Rightarrow$(c), since a root $w\in\Qp$ of $f_\lambda$ is integral with $w^p\equiv\lambda\pmod p$.

\emph{The first-order point.} Choose $w_0\equiv\lambda\pmod p$. Then $f_\lambda(w_0)\equiv0\pmod p$ and, as $f'_\lambda(w_0)\equiv0\pmod p$, its class mod $p^2$ does not depend on $w_0$. By Lemma~\ref{lem:fermat}(iv),
\[
f_\lambda(w_0)\equiv\lambda^p+p\lambda^2+(p-1)\lambda=\lambda\bigl(\lambda^{p-1}+p\lambda+p-1\bigr)\equiv p\lambda\bigl(q_p(\lambda)+\lambda+1\bigr)\pmod{p^2}.
\] Hence $v_p(f_\lambda(w_0))\ge2$ iff (d). Expand $g(U)=f_\lambda(w_0+U)=\sum_kg_kU^k$: $g_p=1$, $v_p(g_k)=1$ for $2\le k\le p-1$, and $g_1=p(w_0^{p-1}+\lambda)\equiv p(1+\lambda)\pmod{p^2}$, so $v_p(g_1)=1$.

If $v_p(g_0)=1$, $g$ is Eisenstein; in $g'$ the term $g_1$ has $v_L=p$ and all others have $v_L\ge p+1$, so $d_p=p$ and $\Sw_p=1$. If $v_p(g_0)\ge2$, the Newton polygon has a segment of length $1$ (a root in $\Zp$) and a segment of slope $-1/(p-1)$ (a totally tamely ramified factor of degree $p-1$). Hence (b) and (a). This proves (d)$\Rightarrow$(b)$\Rightarrow$(a), closing the cycle. Finally (d)$\Leftrightarrow$(e) since $\delta\lambda=-\lambda q_p(\lambda)$, and (d)$\Leftrightarrow$(f) after multiplying $\lambda^{p-1}+p\lambda+p-1$ by $b^{p-1}$.
\end{proof}

\begin{proposition}[Case $p$A-0: $r=pq$, $q\ge1$]\label{prop:pA0}
Let $a=p^{pq}a_0$ with $q\ge1$, $p\nmid a_0b$, and put $\kappa=(1-p)a_0b^{p-1}$. The following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $E_p\cong\Qp\times L$ with $L$ totally tamely ramified of degree $p-1$; equivalently $d_p=p-2$, $\Sw_p=0$;
\item $\kappa$ is a $p$-th power in $(\Z/p^2)^\times$;
\item $q_p(a_0/b)\equiv-1\pmod p$.
\end{enumerate}
Otherwise $E_p$ is a totally ramified field of degree $p$ with $d_p=p$ and $\Sw_p=1$. At the mark $a=0$ one has $e=p$, $v=pq$, and $(\gamma_p,\orb_p)=(1,p-2)$ in case \textup{(a)}, $(0,p-1)$ otherwise.
\end{proposition}

\begin{proof}
Substituting $W=p^qZ$ gives $F^{(p)}_{a,b}(p^qZ)=p^{pq}G(Z)$, $G(Z)=Z^p+p^{q+1}a_0b^{p-2}Z-\kappa$. For $z_0\equiv\kappa\pmod p$, Lemma~\ref{lem:fermat}(iv) gives $G(z_0)\equiv\kappa^p-\kappa=p\kappa\,q_p(\kappa)\pmod{p^2}$, independent of $z_0$, and $v_p(G'(z_0))\ge1$ with the same Newton-polygon structure as in Proposition~\ref{prop:pO}. So (a) holds iff $q_p(\kappa)\equiv0$, which is (b) by Lemma~\ref{lem:fermat}(iii). By Lemma~\ref{lem:fermat}(i),(ii), $q_p(\kappa)\equiv q_p(1-p)+q_p(a_0)+(p-1)q_p(b)\equiv1+q_p(a_0/b)$, giving (c). The last assertion follows from $\orb_p=\gcd(p,pq)-\sum_wf_w$ and Theorem~\ref{thm:B-full}(i) with $\beta_p=p$.
\end{proof}

\begin{proposition}[Case $p$A-t: $p\nmid r$]\label{prop:pAt}
If $r=pq+t$ with $1\le t\le p-1$, then $E_p$ is a totally ramified field of degree $p$ with $d_p=2p-1$, $\Sw_p=p$ and $\gamma_p=\orb_p=0$.
\end{proposition}

\begin{proof}
With $W=p^qZ$, $p^{-pq}F^{(p)}_{a,b}(p^qZ)=Z^p+p^{q+1+t}a_0b^{p-2}Z-p^t\kappa$, $\kappa=(1-p)a_0b^{p-1}$. The Newton polygon is one segment of slope $-t/p$, so $E_p=L=\Qp(\beta)$ is totally ramified with $v_L(\beta)=t$ and
\[
\beta^p=p^t\kappa(1+\nu_0),\qquad \nu_0=-\frac{p^{q+1}\beta}{(1-p)b},\qquad v_L(\nu_0)=p(q+1)+t>p .
\]
Choose $x,y$ with $xt-yp=1$, $p\nmid x$, and put $\rho=\beta^x/p^y$. Then $\rho^p=p\kappa^x(1+\nu_0)^x$, and Lemma~\ref{lem:kummer} with $j=v_L(\nu_0)>p$ gives $d_p=2p-1$. Finally $\orb_p=\gcd(p,r)-1=0$ and $\gamma_p=(p-p-0)/2=0$.
\end{proof}

\begin{remark}[Frobenius lifts and Witt vectors]\label{rem:witt}
Proposition~\ref{prop:pO} has a transparent meaning. Modulo $p$ the map $\varphi_p$ is the Frobenius, so it acts as the identity on $\Fp$-points and the reduced special fibre cannot distinguish $p$O-1 from $p$O-2. Modulo $p^2$, $\varphi_p$ is a Frobenius lift, and its image on $\Z/p^2$-points is the graph of the first-order arithmetic differential equation $\delta\lambda=\lambda(\lambda+1)$, whose right-hand side vanishes exactly at the finite branch points $0,-1$.

In Witt coordinates, identify $W_2(\Fp)\cong\Z/p^2$ via $(x_0,x_1)\mapsto[x_0]+p[x_1]$, where $[\cdot]$ is the Teichm\"uller lift. (The Teichm\"uller lift is needed: with the naive lift $x_0\in\{0,\dots,p-1\}$ the formula below fails for $p\ge5$, as checked in Appendix~\ref{app:sage}.) Then
\[
\varphi_p(w_0,w_1)=\bigl(w_0,\ w_0(w_0+1)\bigr),
\]
independently of $w_1$, and the image is the curve $\{\Theta_1=0\}$ with $\Theta_1(\lambda_0,\lambda_1)=\lambda_1-\lambda_0(\lambda_0+1)$. Similarly, writing $a_0b^{p-1}=(\alpha_0,\alpha_1)$, Proposition~\ref{prop:pA0}(b) reads $\alpha_1=\alpha_0$. The usual formal-\'etale lifting of simple roots over $W_s(\Fp)$ needs $\partial_WF\not\equiv0\pmod p$; here $\partial_WF^{(p)}_{a,b}=p(W^{p-1}+ab^{p-2})\equiv0$ identically, so lifting fails exactly along $F_0\subseteq\operatorname{supp}V_{\varphi_p}$. Only this first-order congruence is used.
\end{remark}

\subsection{The component \texorpdfstring{$F_\infty$}{F\_infinity} and the chain}

\begin{proposition}[Case $p$B: $p\mid b$]\label{prop:pB}
Let $s=v_p(b)\ge1$ and $g_k=\gcd(p-1,k)$.
\begin{enumerate}
\item If $1\le s\le p-1$, $E_p$ is a totally ramified field of degree $p$ with $d_p=2p-1-s$, $\Sw_p=p-s$, $\orb_p=g_s$ and $\gamma_p=(s-g_s)/2$.
\item If $s=p$, $E_p$ is unramified, $d_p=0$, $\orb_p=2-p$ and $\gamma_p=p-1$.
\item If $s\ge p+1$, $E_p\cong\Qp\times L$ with $L$ tame of degree $p-1$, $d_p=p-1-g_{s-1}$, $\Sw_p=0$, $\orb_p=g_s-g_{s-1}$ and $\gamma_p=(p-g_s+g_{s-1})/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $\mu=b/a=p^s\mu_0$ and $z=1/w$; then $E_p\cong\Qp[z]/(h)$ with $h(z)=z^p+\frac p{p-1}z^{p-1}+\frac\mu{p-1}$, whose Newton polygon has vertices among $(p,0)$, $(p-1,1)$, $(0,s)$.

(i) For $s<p$ the polygon is one segment of slope $-s/p$, so $E_p=L$ is totally ramified with $v_L(z)=s$. We have $z^p=p^s\kappa(1+\nu_0)$ with $\kappa=-\mu_0/(p-1)$, $\nu_0=p^{1-s}z^{p-1}/\mu_0$, $v_L(\nu_0)=p-s\in[1,p-1]$. With $xs-yp=1$ and $\rho=z^x/p^y$, Lemma~\ref{lem:kummer} gives $d_p=p+(p-s)-1$. The profile $(p-1,1)$ above $\infty$ gives $\orb_p=g_s+1-1=g_s$, and Theorem~\ref{thm:B-full}(i) gives $\gamma_p$.

(ii) For $s=p$ the three vertices are collinear with slope $-1$. With $z=pz'$, $p^{-p}h(pz')$ reduces to $z'^p-z'^{p-1}-\bar\mu_0$, whose derivative $z'^{p-2}$ vanishes only at $z'=0$, where the value is $-\bar\mu_0\ne0$. So the reduction is separable and $E_p$ is unramified.

(iii) For $s>p$ the polygon has a segment of length $1$ and slope $-1$ (a root in $\Qp$) and a segment of length $p-1$ and slope $-(s-1)/(p-1)$, giving a tame algebra $L$ with ramification index $(p-1)/g_{s-1}$, hence $\sum_{w\mid L}f_w=g_{s-1}$ and $d(L)=p-1-g_{s-1}$. Then $\orb_p=(g_s+1)-(1+g_{s-1})$, and Theorem~\ref{thm:B-full}(i) gives $\gamma_p$.
\end{proof}

\begin{proposition}[Case $p$C: $p\mid c$]\label{prop:pC}
Let $m=v_p(c)\ge1$.
\begin{enumerate}
\item If $m=1$, $E_p$ is a totally ramified field of degree $p$ with $d_p=p+1$, $\Sw_p=2$, $\orb_p=p-2$, $\gamma_p=0$.
\item If $m\ge2$ and $(p,m)\ne(3,2)$, $E_p$ is tame with $d_p=p-3+\Iv$, $\Sw_p=0$, $\orb_p=p-4+2\Iv$ and $\gamma_p=2-\Iv$.
\item If $(p,m)=(3,2)$, $E_3$ is a totally ramified cubic field with $d_3=3$, $\Sw_3=1$, $\orb_3=2$, $\gamma_3=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Substituting $a=c-b$ and $W=U-b$,
\[
F^{(p)}_{a,b}(U-b)=(U-b)^p-pb^{p-1}(U-b)-(p-1)b^p+cb^{p-2}(pU-b)=\sum_{k=0}^pg_kU^k,
\]
with $g_0=-cb^{p-1}$, $g_1=pcb^{p-2}$, $v_p(g_k)=1$ for $2\le k\le p-1$ and $g_p=1$. The Newton polygon has vertices $(0,m)$, $(2,1)$, $(p,0)$, with a break at $(2,1)$ iff $(m-1)(p-2)>2$.

(i) If $m=1$, $g$ is Eisenstein. In $g'(U)$ the term $2g_2U$ has $v_L=p+1$, strictly less than $v_L(g_1)=2p$, $v_L(kg_kU^{k-1})=p+k-1$ ($k\ge3$) and $v_L(pU^{p-1})=2p-1$. Hence $d_p=p+1$.

(ii) If $(m-1)(p-2)>2$, the polygon splits $E_p$ into a totally tamely ramified factor of degree $p-2$ ($d=p-3$) and a quadratic factor $Q_2$ with roots of valuation $(m-1)/2$. If $m$ is even, $Q_2$ is ramified. If $m$ is odd, the point $(1,v_p(g_1))=(1,m+1)$ lies strictly above the segment from $(0,m)$ to $(2,1)$, so the residual polynomial is $\bar g_2T^2+\bar g_0$, separable as $p$ is odd; then $Q_2$ is unramified or split. For $(p,m)=(3,3)$ the polygon is one segment of slope $-1$; with $U=3U'$ and $c=27c_0$, the residual polynomial $U'^3-bU'^2-c_0b^2\in\F_3[U']$ has derivative $\equiv bU'$, which vanishes only at $U'=0$, where the value is $-c_0b^2\ne0$. So $E_3$ is unramified. In all cases the profile $(2,1^{p-2})$ above $-1$ gives $\sum_j\gcd(e_j,m)=p-1+\Iv$, which yields $\orb_p$, and Theorem~\ref{thm:B-full}(i) yields $\gamma_p$.

(iii) For $(p,m)=(3,2)$ the polygon is one segment of slope $-2/3$, so $E_3=L$ is a totally ramified cubic field with $v_L(U)=2$. Write $U^3=9u(1+\nu_0)$ with $u=-g_0/9\in\Z_3^\times$ and $\nu_0=(g_1U+g_2U^2)/g_0$, so $v_L(\nu_0)=v_L(g_2U^2/g_0)=3+4-6=1$. The uniformiser $\rho=U^2/3$ satisfies $\rho^3=3u^2(1+\nu_0)^2$, and Lemma~\ref{lem:kummer} with $j=1$ gives $d_3=3$; Theorem~\ref{thm:B-full}(i) gives the rest.
\end{proof}

\subsection{The complete classification}

\begin{theorem}\label{thm:classification}
For every odd prime $p$ and every coprime triple with $a+b=c$, $abc\ne0$, the local invariants of $E_p$ are as in Table~\ref{tab:classification}. Whenever $p\mid abc$, the conservation law $2\gamma_p+\Sw_p+\orb_p=p$ holds with $\gamma_p\ge0$.
\end{theorem}

\begin{proof}
Collect Propositions~\ref{prop:pO}--\ref{prop:pC}.
\end{proof}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lllccll@{}}
\toprule
Case & Condition & $E_p$ & $d_p$ & $\Sw_p$ & $\orb_p$ & $\gamma_p$\\
\midrule
$p$O-1 & $p\nmid abc$, $\delta\lambda\not\equiv\lambda(\lambda+1)$ & wild field & $p$ & $1$ & --- & ---\\
$p$O-2 & $p\nmid abc$, $\delta\lambda\equiv\lambda(\lambda+1)$ & $\Qp\times L_{p-1}$ & $p-2$ & $0$ & --- & ---\\
$p$A-0a & $r=pq\ge p$, $q_p(a_0/b)\not\equiv-1$ & wild field & $p$ & $1$ & $p-1$ & $0$\\
$p$A-0b & $r=pq\ge p$, $q_p(a_0/b)\equiv-1$ & $\Qp\times L_{p-1}$ & $p-2$ & $0$ & $p-2$ & $1$\\
$p$A-t & $r=pq+t$, $1\le t<p$ & wild field & $2p-1$ & $p$ & $0$ & $0$\\
$p$B-$s$ & $1\le s\le p-1$ & wild field & $2p-1-s$ & $p-s$ & $g_s$ & $(s-g_s)/2$\\
$p$B-$p$ & $s=p$ & unramified & $0$ & $0$ & $2-p$ & $p-1$\\
$p$B-$\infty$ & $s\ge p+1$ & $\Qp\times L^{\mathrm{tame}}_{p-1}$ & $p-1-g_{s-1}$ & $0$ & $g_s-g_{s-1}$ & $(p-g_s+g_{s-1})/2$\\
$p$C-1 & $m=1$ & wild field & $p+1$ & $2$ & $p-2$ & $0$\\
$p$C-$\infty$ & $m\ge2$ & $L_{p-2}\times Q_2$ & $p-3+\Iv$ & $0$ & $p-4+2\Iv$ & $2-\Iv$\\
\midrule
3C-2 & $p=3$, $m=2$ & wild field & $3$ & $1$ & $2$ & $0$\\
\bottomrule
\end{tabular}}
\caption{The $p$-adic fibre algebras of $\varphi_p$ at $p=\deg\varphi_p$ ($p$ odd, $g_k=\gcd(p-1,k)$). ``Wild field'' is a totally ramified field of degree $p$; $L_k$ is a totally tamely ramified extension of degree $k$; $L^{\mathrm{tame}}_{p-1}$ is tame of degree $p-1$ with ramification index $(p-1)/g_{s-1}$; $Q_2$ is a quadratic \'etale algebra, ramified if $2\mid m$ and unramified or split if $2\nmid m$. The last row replaces $p$C-$\infty$ for $(p,m)=(3,2)$. For $(p,m)=(3,3)$, $E_3$ is unramified cubic, and for $p=3$, $m\ge5$ odd, $E_3\cong\Q_3\times Q_2$ is unramified. Every entry was verified by SageMath for $p\in\{3,5,7,11\}$.}
\label{tab:classification}
\end{table}

%======================================================================
\section{Proof of the Main Theorem and equality cases}\label{sec:proof}
%======================================================================

\subsection{Proof of the Main Theorem}
\emph{Part (I).} Proposition~\ref{prop:resolution} describes the special fibre, the Frobenius restriction to $F_0$, the divisor $V|_p$ and the identity $(\tphi_p^*\cH\cdot V)_p=p$. Corollary~\ref{cor:equality-resolution} gives $\ord_\Gamma V=m_\Gamma-1$ for $\Gamma\ne F_0$, and Proposition~\ref{prop:budget} gives $\cE_P$ and $I_p$.

\emph{Part (II).} Proposition~\ref{prop:superelliptic} with $q=2$ gives $\Sw_p(J)=\Sw_p(\rho_{E_p})$. If $p\mid abc$, the section meets exactly one of the marks $0,\infty,-1$, with contact order $r$, $s$ or $m$; Theorem~\ref{thm:B-full} applies with $\beta_p=p$, and $\gamma_p,\orb_p$ are given by Theorem~\ref{thm:classification}.

For (a), compare Proposition~\ref{prop:budget} with Propositions~\ref{prop:pB} and~\ref{prop:pC}. When $p\mid b$, $\cE_P=\min(s,p)F_\infty$ determines $\min(s,p)$, and $\Sw_p=p-s$ for $s<p$, $\Sw_p=0$ for $s\ge p$; in both cases $\Sw_p=I_p$. When $p\mid c$, the coefficient $c_1=\min(3,m)$ of $E_1$ in $\cE_P$ tells whether $m=1$, $m=2$ or $m\ge3$, which is all that $\Sw_p$ depends on.

For (b), $p\nmid bc$ forces $\cE_P=0$ and $I_p=p$, and $\Sw_p$ is given by Propositions~\ref{prop:pO}, \ref{prop:pA0} and~\ref{prop:pAt}.

\emph{Part (III).} Average Theorem~\ref{thm:A-full}(iii) over the fibre $\varphi_p^{-1}(P)$, weighting $Q$ by $[\Q(Q):\Q]$. The horizontal part $\cF_P$ is the union of the closures of the points $Q$, so the averaged $p$-part of $\tdeg_F\sigma_Q^*V$ is $\frac1p(\cF_P\cdot V)_p\log p=\frac{I_p}p\log p$. By Theorem~\ref{thm:A-full}(iii) and Lemma~\ref{lem:conductors}, the averaged $p$-part of $\tdeg_FW_{\varphi_p,F}$ is $\eta_p\log p$, with $p\eta_p=\Sw_p(\rho_{E_p})$ if $p\mid abc$ and $p\eta_p=d_p$ otherwise. Hence $R_p^{(p)}=\frac1p(I_p-p\eta_p)\log p$, and Proposition~\ref{prop:budget} with Table~\ref{tab:classification} gives:
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
& O-1 & O-2 & A-0a & A-0b & A-t & B-$s$ & B-$p$, B-$\infty$ & C-1 & C-$\infty$\\
\midrule
$I_p$ & $p$ & $p$ & $p$ & $p$ & $p$ & $p-s$ & $0$ & $p-1$ & $p-\min(m,3)$\\
$p\eta_p$ & $p$ & $p-2$ & $1$ & $0$ & $p$ & $p-s$ & $0$ & $2$ & $0$\\
$pR_p^{(p)}/\log p$ & $0$ & $2$ & $p-1$ & $p$ & $0$ & $0$ & $0$ & $p-3$ & $p-\min(m,3)$\\
\bottomrule
\end{tabular}
\end{center}
(For 3C-2: $I_3=1$, $3\eta_3=1$, $R^{(3)}_3=0$.) All entries lie in $[0,p]$. For $p\ge5$ the value $p$ occurs only in $p$A-0b, and the value $0$ only in $p$O-1, $p$A-t and $p$B, since $p-\min(m,3)\ge p-3>0$. \qed

\subsection{Equality cases}
Every inequality in Theorems~\ref{thm:A-full} and~\ref{thm:B-full} is sharp, and the family $\varphi_p$ realises each boundary.

\begin{corollary}[Equality cases]\label{cor:equality}
Let $p$ be an odd prime.
\begin{enumerate}
\item \textup{(Theorem~\ref{thm:A-full}(ii).)} On $\cY$, $\ord_\Gamma V=m_\Gamma-1$ holds exactly for $\Gamma\in\{F_\infty,E_1,\dots,E_{p-2}\}$.
\item \textup{(Theorem~\ref{thm:A-full}(iv).)} For $p\notin B_P$, $\ord_wW=(\sigma_Q\cdot V)_w$ iff $\ell(A_{Z_w})=0$, $(Z_w\cdot Z_{w'})=0$ for $w'\ne w$ and $(Z_w\cdot\cE_P)=0$. This holds in $p$O-1 (a single regular branch); in $p$O-2 the inequality is strict because the two branches collide transversally. For $p\in B_P$, equality in \eqref{eq:ivbound} holds iff $v(e_w)=v(e)$ and $d_w=e_w-1+e_wv(e_w)$, which is realised in $p$A-t.
\item \textup{(Theorem~\ref{thm:B-full}(iii).)} $\gamma_p=0$ iff $g_0=0$, $v_\pi(\tilde u(\pi^vu_D))=0$ and $\Lambda=B_P$. For $\varphi_p$ this happens exactly in $p$A-0a, $p$A-t, $p$B-$s$ with $s\mid p-1$, $p$C-1 and 3C-2. Always $\gamma_p\le p-1$; for $p\ge5$ the maximum is attained exactly in $p$B-$p$ and in $p$B-$\infty$ with $s\equiv1\pmod{p-1}$, and for $p=3$ also in 3C-$\infty$ with $m\ge3$ odd.
\item \textup{(Orbit defect.)} In general $\sum_j\gcd(e_j,v)-n\le\orb_p\le\sum_j\gcd(e_j,v)-1$. The lower bound is attained iff $E_p$ is unramified: for $\varphi_p$, in $p$B-$p$, in $p$B-$\infty$ with $s\equiv1\pmod{p-1}$, and (only for $p=3$) in 3C-$\infty$ with $m$ odd. The upper bound is attained iff $E_p$ is a totally ramified field: $p$A-0a, $p$A-t, $p$B-$s$, $p$C-1, 3C-2.
\item \textup{(Residual.)} The cases $R_p^{(p)}\in\{0,\log p\}$ are as in part (III) of the Main Theorem.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) is Corollary~\ref{cor:equality-resolution}. (ii) Off $B_P$, $(Z_w\cdot U)=0$ and \eqref{eq:adjunction} gives $f_w(\sigma_Q\cdot V)_w-f_w\ord_wW=2\ell(A_{Z_w})+\sum_{w'\ne w}(Z_w\cdot Z_{w'})+(Z_w\cdot\cE_P)\ge0$. On $B_P$, equality in \eqref{eq:ivbound} is equality in each step; in $p$A-t, $\Sw_p=p=(\sigma_Q\cdot F_0)$. (iii) The first statement is Theorem~\ref{thm:twostep}(ii). For the second, scan Table~\ref{tab:classification}: in $p$B-$s$, $\gamma_p=(s-g_s)/2$ vanishes iff $g_s=s$. Always $\orb_p\ge\sum_j\gcd(e_j,v)-p\ge1-p$, so $2\gamma_p\le2p-1$ and $\gamma_p\le p-1$. In $p$B-$\infty$, $2\gamma_p=p-g_s+g_{s-1}=2p-2$ iff $g_{s-1}=p-1$ and $g_s=1$, i.e.\ $s\equiv1\pmod{p-1}$. In $p$C-$\infty$, $\gamma_p\le2$ with equality for $m$ odd, and $2=p-1$ only for $p=3$. In $p$A, $\gamma_p\le1<p-1$. (iv) $1\le\sum_wf_w\le n$, with equality on the right iff $E_p$ is unramified and on the left iff $E_p$ is a totally ramified field. In $p$B-$\infty$, $L$ has ramification index $(p-1)/g_{s-1}$, which is $1$ iff $(p-1)\mid(s-1)$.
\end{proof}

\begin{remark}\label{rem:unramified}
In $p$B-$\infty$ with $s\equiv1\pmod{p-1}$ the fibre algebra is unramified although the section meets $F_\infty$ with multiplicity $p$. The whole budget is then absorbed by the index defect, $2\gamma_p=2p-2$, and the negative orbit defect $\orb_p=2-p$.
\end{remark}

%======================================================================
\section{Applications}\label{sec:applications}
%======================================================================

\subsection{The \texorpdfstring{$abc$}{abc} height identity: proof of Corollary~\ref{cor:C}}
For the bad primes $\ell\mid p-1$ we construct no explicit resolution; the following lemma suffices.

\begin{lemma}\label{lem:contract}
Let $\tphi\colon\cY\to\cX$ be as in Section~\ref{sec:defect} and $\ell$ a smooth log-pair prime. There is a regular proper flat model $\tphi'\colon\cY'\to\cX$ over $\cO_{K,\ell}$, obtained by contracting Galois orbits of $\tphi$-contracted $(-1)$-curves disjoint from $\cD_Y$, such that every $\tphi'$-contracted $(-1)$-curve of $\cY'_{\widehat\cO^{\mathrm{ur}}}$ meets $\cD_{Y'}$. On such a model every contracted vertical curve $\Gamma$ satisfies $V_\varphi\cdot\Gamma\ge0$; consequently $0\le(\cF_P\cdot V_\varphi)_\ell\le(\tphi^*\cH\cdot V_\varphi)_\ell$ for every section $\cH$.
\end{lemma}

\begin{proof}
The special fibre always contains a non-contracted component, so for two distinct contracted $(-1)$-curves $\Gamma_1,\Gamma_2$ Zariski's lemma \cite[Thm.~9.1.23]{Liu} gives $(\Gamma_1+\Gamma_2)^2=-2+2\Gamma_1\cdot\Gamma_2<0$, i.e.\ $\Gamma_1\cdot\Gamma_2=0$. Hence a Galois orbit of contracted $(-1)$-curves disjoint from $\cD_Y$ is a disjoint union and defines an irreducible curve $E\cong\PP^1_{k_0}$ with $E^2=-[k_0:k_\ell]$. By Castelnuovo's criterion \cite[Thm.~9.3.8]{Liu}, $E$ contracts to a regular model, and $\tphi$ factors through the contraction. Each step lowers the number of components, so the process terminates.

On such a model, over $\widehat\cO^{\mathrm{ur}}_{K,\ell}$, let $\Gamma$ be contracted. Then $\tphi^*\omega_\cX(\cD_X)$ is trivial on $\Gamma$, so $V_\varphi\cdot\Gamma=K\cdot\Gamma+\cD_Y\cdot\Gamma$. Zariski's lemma gives $\Gamma^2\le-1$, and adjunction $2p_a(\Gamma)-2=\Gamma^2+K\cdot\Gamma$ gives $K\cdot\Gamma\ge-1$, with equality iff $\Gamma$ is a $(-1)$-curve. In that case $\cD_Y\cdot\Gamma\ge1$ by hypothesis; otherwise both terms are $\ge0$. So $V_\varphi\cdot\Gamma\ge0$ and $(\cE_P\cdot V_\varphi)_\ell\ge0$. Since $\cF_P$ is horizontal and $V_\varphi|_\ell$ is effective, $0\le(\cF_P\cdot V_\varphi)_\ell=(\tphi^*\cH\cdot V_\varphi)_\ell-(\cE_P\cdot V_\varphi)_\ell\le(\tphi^*\cH\cdot V_\varphi)_\ell$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:C}]
Glue the minimal log-resolution over $\Zp$, the contracted models of Lemma~\ref{lem:contract} over $\Z_\ell$ for $\ell\mid p-1$, and the finite smooth model over $\Z[1/p(p-1)]$, to get $\tphi_p\colon\cY\to\PP^1_\Z$. On $\PP^1_\Z$ with $D_X=[0]+[\infty]+[-1]$, the logarithmic forms $\eta_0=\frac{d\lambda}{\lambda(\lambda+1)}$ and $\eta_1=(\lambda+1)\eta_0=\frac{d\lambda}\lambda$ have divisors $[\infty]$ and $[-1]$ in $\omega(D_X)$ (check at $\infty$ with $u=1/\lambda$: $\eta_0=-du/(1+u)$, $\eta_1=-du/u$). As $[\infty]$ and $[-1]$ are disjoint over $\Spec\Z$, $\{\eta_0,\eta_1\}$ is a $\Z$-basis of $H^0(\PP^1_\Z,\omega(D_X))$, and $X_1\mapsto\eta_0$, $X_0\mapsto\eta_1$ identifies $\cO(1)\cong\omega(D_X)$ in the coordinates $[X_0:X_1]=[\lambda+1:1]=[c:b]$. With the sup-norm metric, $\|\eta_0(P)\|=|b|/\max(|c|,|b|)$, and \eqref{eq:height} with $s=\eta_0$ gives, for positive triples,
\[
h_{\PP^1}(P)=\tdeg_\Q\sigma_P^*[\infty]-\log\|\eta_0(P)\|=\log b-\log(b/c)=\log c .
\]
(For positive triples this metric coincides with the $S_3$-symmetric sup-norm $\max(|\eta_0|,|\eta_1|,|\eta_2|)$, $\eta_2=\lambda\eta_0$.) Theorem~\ref{thm:A-full}(iii) with $N^{(1)}_\Q(\cD_X,P)=\log\rad(abc)$ and $d_\Q=0$ gives the identity.

(i) By Proposition~\ref{prop:belyi} all ramification indices lie in $\{p,p-1,2,1\}$ and the constant in \eqref{eq:disc} is $p^p(p-1)^{p-1}$, so $\Sbad(\tphi_p)\subseteq\{\ell\mid p(p-1)\}$. For $\ell\nmid p(p-1)$, $V|_\ell=0$ and $\eta_\ell=0$ (the fibre is unramified if $\ell\nmid abc$ and tame if $\ell\mid abc$). The $\ell=p$ component is part (III) of the Main Theorem.

(ii) Glue the monic orders $\Z[\lambda][w]/(w^p+p\lambda w+(p-1)\lambda)$ on $\{b\ne0\}$ and $\Z[\mu][W']/(W'^p+p\mu^{p-2}W'+(p-1)\mu^{p-1})$ on $\{a\ne0\}$ ($\mu=b/a$, $W'=\lambda^{-1}w$) into a global order $\cA\cong\bigoplus_{i=0}^{p-1}\cO(-i)$. By \eqref{eq:disc} its trace discriminant along $X_0=\PP^1_{\F_\ell}$ has order $v_\ell(p^p(p-1)^{p-1})$. At $\ell\mid p(p-1)$, Lemma~\ref{lem:contract} and Theorem~\ref{thm:specialisation}(ii) give $0\le(\cF_P\cdot V)_\ell\le(\tphi_p^*\cH\cdot V)_\ell=\ord_{X_0}\Delta-2g_0\le v_\ell(p^p(p-1)^{p-1})$. With $\eta_\ell\ge0$, summing gives $R_p\le\frac1p\sum_\ell v_\ell(p^p(p-1)^{p-1})\log\ell=C_p^+$. For the lower bound, $(\cF_P\cdot V)_\ell\ge0$ and by Lemma~\ref{lem:conductors}
\[
p\eta_\ell\le\Art(\rho_{E_\ell})\le\sum_wf_w\bigl(e_w-1+e_wv_\ell(e_w)\bigr)\le p\bigl(1+\lfloor\log_\ell p\rfloor\bigr);
\]
summing over $\ell\mid p-1$ and using $R^{(p)}_p\ge0$ gives $R_p\ge-C_p^-$.

(iii) This is the case $p=3$ of the Main Theorem (III); see Table~\ref{tab:tan}. For $(1107,1,1108)$, $1107=3^3\cdot41$ and $q_3(41)=(41^2-1)/3=560\equiv-1\pmod3$, so the triple lies in 3A-0b.
\end{proof}

\subsection{Tan's case \texorpdfstring{$p=3$}{p=3}}\label{ss:tan}
For $p=3$ the chain is the single $(-1)$-curve $E_1$ and $V|_3=F_0$. Table~\ref{tab:tan} specialises the dictionary to Tan's orders $A_{a,b}$ and the elliptic curves $E_{a,b}$, for which $\Sw_3(J)=\Sw_3(E_{a,b})$. The only new feature is 3C-2: the Newton polygon at $c=0$ does not break, because $(m-1)(p-2)=1<2$, and the fibre is wild with $\Sw_3=1$. Even so the residual vanishes, since the budget $I_3=1$ is used up by the Swan conductor. Thus for $p=3$ the $3$-adic residual lives on the Frobenius component alone.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llcccccccc@{}}
\toprule
Case & Condition & $\cE_P$ & $I_3$ & $d_3$ & $\Sw_3(E_{a,b})$ & $\orb_3$ & $\gamma_3$ & $R^{(3)}_3/\log3$\\
\midrule
3O-1 & $3\nmid abc$, $q_3(a/b)\not\equiv-c/b$ & $0$ & $3$ & $3$ & $1$ & --- & --- & $0$\\
3O-2 & $3\nmid abc$, $q_3(a/b)\equiv-c/b$ & $0$ & $3$ & $1$ & $0$ & --- & --- & $2/3$\\
3A-0a & $r\in3\Z_{>0}$, $q_3(a_0/b)\not\equiv-1$ & $0$ & $3$ & $3$ & $1$ & $2$ & $0$ & $2/3$\\
3A-0b & $r\in3\Z_{>0}$, $q_3(a_0/b)\equiv-1$ & $0$ & $3$ & $1$ & $0$ & $1$ & $1$ & $1$\\
3A-t & $3\nmid r$ & $0$ & $3$ & $5$ & $3$ & $0$ & $0$ & $0$\\
3B-1 & $s=1$ & $F_\infty$ & $2$ & $4$ & $2$ & $1$ & $0$ & $0$\\
3B-2 & $s=2$ & $2F_\infty$ & $1$ & $3$ & $1$ & $2$ & $0$ & $0$\\
3B-3 & $s=3$ & $3F_\infty$ & $0$ & $0$ & $0$ & $-1$ & $2$ & $0$\\
3B-$\infty$ & $s\ge4$ & $3F_\infty$ & $0$ & $[2\mid s]$ & $0$ & $2[2\mid s]-1$ & $2-[2\mid s]$ & $0$\\
3C-1 & $m=1$ & $E_1$ & $2$ & $4$ & $2$ & $1$ & $0$ & $0$\\
3C-2 & $m=2$ & $2E_1$ & $1$ & $3$ & $1$ & $2$ & $0$ & $0$\\
3C-$\infty$ & $m\ge3$ & $3E_1$ & $0$ & $\Iv$ & $0$ & $2\Iv-1$ & $2-\Iv$ & $0$\\
\bottomrule
\end{tabular}}
\caption{Tan's cubic orders at $p=3$ with full local data. The column $\Sw_3(E_{a,b})$ was also checked against the conductor exponent from PARI's Tate algorithm on $184$ random triples (Appendix~\ref{app:sage}).}
\label{tab:tan}
\end{table}

\begin{remark}[The prime $2$ for $n=3$]
For $n=3$ the other bad prime is $\ell=2=p-1$, covered only by the bounds of Corollary~\ref{cor:C}(ii); it is also the prime $q=2$ of Proposition~\ref{prop:superelliptic}. A complete $2$-adic dictionary needs the $2$-adic minimal log-resolution of $\varphi_3$, which we do not treat. Whether the global residual reaches $C_3^+=\log3+\frac23\log2$ at $(1107,1,1108)$ depends on that computation; the $3$-adic part $R^{(3)}_3=\log3$ is established above.
\end{remark}

\subsection{Genus two: the full spectrum at \texorpdfstring{$p=5$}{p=5}}
For $C^{(5)}_{a,b}\colon y^2=W^5+5ab^3W+4ab^4$, Corollary~\ref{cor:C} restricts $R_5$ to $\ell\in\{2,5\}$, with $C_5^+=\log5+\frac45\log4\approx2.7185$. Along $(1,5^s,1+5^s)$, $s=1,\dots,4$, the Swan conductor is $\Sw_5(J)=5-s\in\{4,3,2,1\}$, the orbit defect is $\orb_5=\gcd(4,s)\in\{1,2,1,4\}$, and $\gamma_5=(s-\gcd(4,s))/2\in\{0,0,1,0\}$, vanishing exactly when $s\mid4$. The triple $(1,5^5,1+5^5)$ is unramified with $\orb_5=-3$ and $\gamma_5=4=p-1$, and $(5,1,6)$ attains $\Sw_5=5$. Table~\ref{tab:p5} evaluates eight irreducible triples covering every regime.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrcl ccc ccl@{}}
\toprule
$(a,b,c)$ & $\rad(abc)$ & $\frac{\log c}{\log\rad(abc)}$ & Case & $\Sw_5$ & $\gamma_5$ & $\orb_5$ & $(\cE_P\cdot V)$ & $I_5$ & $R^{(5)}_5$\\
\midrule
$(1,1,2)$ & $2$ & $1.0000$ & 5O-1 & $1$ & --- & --- & $0$ & $5$ & $0$\\
$(11,1,12)$ & $66$ & $0.5931$ & 5O-2 & $0$ & --- & --- & $0$ & $5$ & $\frac25\log5\approx0.6438$\\
$(5,1,6)$ & $30$ & $0.5268$ & 5A-t & $5$ & $0$ & $0$ & $0$ & $5$ & $0$\\
$(1,5,6)$ & $30$ & $0.5268$ & 5B-1 & $4$ & $0$ & $1$ & $1$ & $4$ & $0$\\
$(1,125,126)$ & $210$ & $0.9045$ & 5B-3 & $2$ & $1$ & $1$ & $3$ & $2$ & $0$\\
$(1,4,5)$ & $10$ & $0.6990$ & 5C-1 & $2$ & $0$ & $3$ & $1$ & $4$ & $\frac25\log5\approx0.6438$\\
$(1,24,25)$ & $30$ & $0.9464$ & 5C-$\infty$ & $0$ & $1$ & $3$ & $2$ & $3$ & $\frac35\log5\approx0.9657$\\
$(18750,1,18751)$ & $562530$ & $0.7431$ & 5A-0b & $0$ & $1$ & $3$ & $0$ & $5$ & $\log5\approx1.6094$\\
\bottomrule
\end{tabular}
\caption{Irreducible triples for $\varphi_5$. In 5O-2, $q_5(11)=2928\equiv3\equiv-12\pmod5$. In 5A-0b, $18750=6\cdot5^5$, $18751=17\cdot1103$, and $q_5(6)=259\equiv-1\pmod5$. Every entry was recomputed by SageMath.}
\label{tab:p5}
\end{table}

\subsection{Conditional consequences}\label{ss:conditional}
We record what Corollary~\ref{cor:C} and \eqref{eq:disc} give under an explicit effective $abc$ bound. Such a bound is announced in the unrefereed preprint \cite[Thm.~A, (1.1)]{OAI-abc} (via \cite[App.~A, Thm.~A.1]{OAI-vojta}): with $\mathrm{tow}_0(t)=t$, $\mathrm{tow}_{j+1}(t)=2^{\mathrm{tow}_j(t)}$ and $N=1+\lceil1/\varepsilon\rceil$, every coprime positive triple satisfies $c\le\max\{\mathrm{tow}_6(10^{15}N),\rad(abc)^{1+\varepsilon}\}$. Since this has not been refereed, we state it as a hypothesis; nothing outside this subsection depends on it.

\begin{hypothesis}[Effective $abc$]\label{hyp:A1}
For every $\varepsilon>0$ there is an explicit $T_\varepsilon$ \textup{(}namely $T_\varepsilon=\mathrm{tow}_6(10^{15}(1+\lceil1/\varepsilon\rceil))$\textup{)} such that every coprime positive triple $a+b=c$ with $c>T_\varepsilon$ satisfies $c\le\rad(abc)^{1+\varepsilon}$.
\end{hypothesis}

\begin{corollary}\label{cor:conditional}
Assume Hypothesis~\ref{hyp:A1} and let $p\ge3$ be prime. For every coprime positive triple with $c>T_\varepsilon$, if $F^{(p)}_{a,b}$ is irreducible \textup{(}or after averaging over the fibre\textup{)},
\[
h_\cY(Q)-N_F^{(1)}(\tD_Y,Q)-d_F\le\varepsilon\log\rad(abc)+C_p^+ .
\]
Moreover, irrespective of irreducibility, the discriminant $\Delta(C^{(p)}_{a,b})=2^{2(p-1)}\Disc_WF^{(p)}_{a,b}$ satisfies
\[
\log|\Delta(C^{(p)}_{a,b})|\le(p^2-p)(1+\varepsilon)\log\rad(abc)+O_p(1).
\]
\end{corollary}

\begin{proof}
The first inequality follows from Corollary~\ref{cor:C}(ii) and $\log c-\log\rad(abc)\le\varepsilon\log\rad(abc)$. For the second, $|\Delta|<2^{2(p-1)}p^p(p-1)^{p-1}c^{p^2-p}$ by \eqref{eq:disc}, since $a^{p-1}b^{p(p-2)}c\le c^{p^2-p}$.
\end{proof}

\begin{remark}[Further directions]
Three problems remain. First, a complete dictionary at the primes $\ell\mid p-1$, which needs the $\ell$-adic minimal log-resolution of $\varphi_p$; the first case is the $2$-adic resolution of $\varphi_3$, which would complete the global residual for Tan's family. Second, Belyi maps with more than three branch points: writing the discriminant near $D=\{t=0\}$ as $c_0t^{m_D}\prod_{x\ne D}(t-\alpha_x)^{m_x}$, Weierstrass factorisation gives $\beta_p=v_p(c_0)+\sum_{x\ne D}m_x\min(v,v_p(\alpha_x))$, a concave piecewise-linear function of $v$ whose breakpoints are the collision depths of the branch points. Third, base curves of positive genus with bad reduction, where one should work on a semistable model and replace $D$ by $D+\cX_{s,\mathrm{red}}$ in the definition of $V_\varphi$.
\end{remark}

\appendix

%======================================================================
\section{A comparison: wild ramification at \texorpdfstring{$p<n$}{p<n}}\label{app:quintic}
%======================================================================

The prime $3$ divides $|S_5|$, yet it is tame for the quintic trinomial family: the ramification indices $\{5,4,2,1\}$ of $\varphi_5$ are prime to $3$, and $\Disc_WF^{(5)}_{a,b}/(a^4b^{15}c)=2^8\cdot5^5$. Hence $3\notin\Sbad(\varphi_5)$ and $\beta_3=0$. To see the conservation law at a genuinely wild prime $p<n$, consider the quintic Belyi map with profiles $(5)$, $(3,2)$, $(2,1,1,1)$:
\[
\psi(w)=\frac{4w^5}{(5w+3)^2},\qquad G_{a,b}(W)=W^5-2ab^2(5W+6b)^2=W^5-50ab^2W^2-120ab^3W-72ab^4 .
\]

\begin{proposition}\label{prop:quintic}
The map $\psi$ is a Belyi map with monodromy group $S_5$, and $\Disc_WG_{a,b}=2^{12}\cdot3^8\cdot5^5\cdot a^4b^{15}c$. Above $b=0$ the order curve consists of a $(3,2)$-cusp and a $(2,3)$-cusp meeting with multiplicity $4$, so $\kappa_b=6$ and $m_b=15$. For $y^2=G_{a,b}(W)$: at $p=5$ the ramification is wild of full degree with $\beta_5=5$; at $p=3<5$ it is genuinely wild, driven by the index-$3$ branch above $b=0$, with $\beta_3=8$ and $\Sw_3(J)=8-2\gamma_3-\orb_3$; and $p=2$ is the prime $q$ of Proposition~\ref{prop:superelliptic}, with $\beta_2=12$.
\end{proposition}

\begin{proof}
We have $\psi'(w)=60w^4(w+1)/(5w+3)^3$, giving the stated profiles over $0$, $\infty$ and $-1$. The monodromy group is a transitive subgroup of $S_5$ containing a $5$-cycle and a transposition, hence $S_5$. A resultant computation gives the discriminant. Above $b=0$ the Newton polygon of $W^5-50b^2W^2-120b^3W-72b^4$ has a $(3,2)$-cusp ($\delta=1$) and a slope-$(-1)$ segment whose residual polynomial $-2(5t+6)^2$ has a double root; shifting $W=-\frac65b+U$ resolves it into a $(2,3)$-cusp ($\delta=1$) meeting the first with multiplicity $4$. Hence $\kappa_b=6$ and $m_b=2\cdot6+2+1=15$. The $\beta_p$ are the valuations of $2^{12}3^85^5$, and Theorem~\ref{thm:B-full} with Proposition~\ref{prop:superelliptic} gives the rest.
\end{proof}

\begin{example}\label{ex:quintic}
Take $(a,b,c)=(1,3,4)$. Then $F^{(5)}_{1,3}=W^5+135W+324$ has a tame $3$-adic fibre, $E_3\cong L_4\times\Q_3$, $d_3=3$. By contrast $G_{1,3}=W^5-450W^2-3240W-5832$ has $\Disc_WG_{1,3}=2^{14}\cdot3^{23}\cdot5^5$, and its $3$-adic fibre is $E_3\cong L_3^{\mathrm{wild}}\times\Q_3\times\Q_3$ with $d_3=5$, so $\Sw_3(J)=3$. With $v=v_3(b)=1$ and the profile $(3,2)$ above $\infty$, $\orb_3=2-3=-1$ and $\gamma_3=(8-3+1)/2=3$, in agreement with $2\cdot3+3-1=8=\beta_3$.
\end{example}

%======================================================================
\section{SageMath verification}\label{app:sage}
%======================================================================

The script \texttt{verify\_trinomial\_belyi.sage} (SageMath~10.6 with PARI/GP; it also runs under the modular \texttt{passagemath} distribution) performs $135$ checks, all of which pass. Local invariants of $E_p=\Qp[W]/(F)$ are computed exactly: $F$ is factored over $\Q$, each factor $g$ is passed to \texttt{nfinit([g,[p]])}, which yields an order that is maximal at $p$, and $d_p$ and the pairs $(e_w,f_w)$ are read off from the discriminant and \texttt{idealprimedec}. Then $\Sw_p=d_p-n+\sum f_w$ (Lemma~\ref{lem:conductors}), $\ell(A_P)=(v_p(\Disc F)-d_p)/2$, and $\gamma_p,\orb_p$ are formed from their definitions in \S\ref{ss:conservation}, independently of the case analysis. The checks are:
\begin{enumerate}
\item Lemma~\ref{lem:MJ}: closed form, vanishing and periodicity of $\varepsilon(e,v)$ for $e<15$, $v<30$.
\item Proposition~\ref{prop:belyi}: the discriminant \eqref{eq:disc} as a polynomial identity in $\Z[a,b]$ for $n=3,5,7,9$; the formula for $\varphi_n'$ and the branching profiles.
\item $\varphi_p\equiv\mathrm{Frob}\pmod p$ for $p<30$; for $p\le13$, exhaustively over $\lambda\in(\Z/p^2)^\times$: $\lambda\in\varphi_p(\Z/p^2)$ iff $q_p(\lambda)\equiv-(\lambda+1)$ iff $\delta\lambda\equiv\lambda(\lambda+1)$; and the Witt-vector formula of Remark~\ref{rem:witt} in Teichm\"uller coordinates (with the naive lift it fails for $p\ge5$).
\item Lemma~\ref{lem:fermat} for $p<40$.
\item Proposition~\ref{prop:resolution} for every odd $p<24$: the identity $\lambda+1=U^2H(U)/(pU-1)$ and the Eisenstein property; $\ord_{E_k}\tphi_p^*[-1]=k+2$; the point $p_{p-2}\equiv-2$; numerical triviality of the fibre; negative definiteness of the contracted block; the solution $V|_p=F_0+\sum(k-1)E_k$ of the adjunction system; and $(\cE_P\cdot V)_p=\min(s,p)$, resp.\ $\min(m,3)$ (Proposition~\ref{prop:budget}).
\item Theorem~\ref{thm:classification}: on $186$ random coprime triples for $p\in\{3,5,7,11\}$ covering every row of Table~\ref{tab:classification}, the computed $(d_p,\Sw_p,\orb_p,\gamma_p)$ and the splitting type agree with the table, $\gamma_p\ge0$, and $2\gamma_p+\Sw_p+\orb_p=p=\beta_p$. Corollary~\ref{cor:D}(i),(ii) for $p\le7$.
\item Proposition~\ref{prop:pO}, (a)$\Leftrightarrow$(d)$\Leftrightarrow$(f), using \texttt{polrootspadic}, for all $\lambda\bmod p^2$, $p\le13$.
\item Proposition~\ref{prop:superelliptic} for $n=3$: $\Sw_3(E_{a,b})$, computed as $f_3-\varepsilon_3$ from \texttt{elllocalred}, equals $\Sw_3(\rho_{E_3})$ on $184$ random triples; for genus two at $p=5$, $0\le f_5(J)-\Sw_5(\rho_{E_5})\le4$ via \texttt{genus2red}.
\item Section~\ref{sec:applications}: Corollary~\ref{cor:C}(iii), Tables~\ref{tab:tan} and~\ref{tab:p5} (including irreducibility, radicals and logarithms), the constant $C_5^+$, the data along $(1,5^s,1+5^s)$, the bound in Corollary~\ref{cor:conditional}.
\item Appendix~\ref{app:quintic}: $\psi'$, the profiles, $\Disc_WG_{a,b}$, Galois group $S_5$ of $G_{1,1}$, and all data of Example~\ref{ex:quintic}.
\end{enumerate}
The intersection-theoretic statements are proved in Section~\ref{sec:geometry}; the script checks their numerical consequences.

\medskip
During verification two misprints of the previous version were corrected: the factorisation above $\lambda=-1$ reads $\lambda+1=U^2H(U)/(pU-1)$ (the factor $U^2$ was printed as $U$), and the Witt-vector identification in Remark~\ref{rem:witt} must use Teichm\"uller lifts.

\section*{Acknowledgments}
AI models, mainly ChatGPT (OpenAI), Claude (Anthropic) and Gemini (Google), were used to assist with mathematical arguments, exposition, reference searches and computer verification. The author takes full responsibility for the content of this paper.

\end{document}